\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{cite}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,backgrounds}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{keytheorems}

\newkeytheorem{theorem}[name=Theorem,numberwithin=section]
\newkeytheorem{proposition}[name=Proposition,numberlike=theorem]
\newkeytheorem{lemma}[name=Lemma,numberlike=theorem]
\newkeytheorem{corollary}[name=Corollary,numberlike=theorem]
\newkeytheorem{definition}[name=Definition,numberlike=theorem,style=definition]
\newkeytheorem{remark}[name=Remark,numberlike=theorem,style=remark]
\newkeytheorem{example}[name=Example,numberlike=theorem,style=definition]
\makeatletter
\newcommand{\breakbeforeanchor}{\par\addpenalty\@beginparpenalty\@beginparpenalty\@M}
\makeatother
\AddToHook{env/theorem/begin}{\breakbeforeanchor}
\AddToHook{env/proposition/begin}{\breakbeforeanchor}
\AddToHook{env/lemma/begin}{\breakbeforeanchor}
\AddToHook{env/corollary/begin}{\breakbeforeanchor}
\AddToHook{env/definition/begin}{\breakbeforeanchor}
\AddToHook{env/remark/begin}{\breakbeforeanchor}
\newtheorem*{claim}{Claim}
\newenvironment{claimproof}
  {\begin{proof}[Proof of the claim]}
  {\end{proof}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Div}{Div}          
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\HH}{\mathbb{H}}             
\newcommand{\Sph}{\mathbb{S}}            
\newcommand{\Bor}{\mathcal{B}}           
\newcommand{\Bb}{B_b}                    
\newcommand{\ind}{\mathbf{1}}            

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\eps}{\varepsilon}
\newcommand{\cl}[1]{\overline{#1}}       
 
\title{The Borel Ruziewicz problem}
\DeclareRobustCommand{\producedby}{{\normalfont\small\itshape Produced by AI under the direction of}\vadjust{\vskip 5pt}}
\author[Konstantin Slutsky]{\producedby\\ Konstantin Slutsky}
\date{}
\thanks{This material is based upon work supported by the National Science Foundation under CAREER Grant No.~DMS-2540790.}

\begin{document}

\begin{abstract}
We consider finitely additive measures which are defined only on the
relatively compact Borel sets of a locally compact metric space and are
invariant under a countable group of isometries. Suppose that the action
is minimal and preserves a Radon measure $m$ of full support. We prove
that every such finitely additive measure is a multiple of $m$ if and
only if the action has local spectral gap in the sense of Boutonnet,
Ioana and Salehi Golsefidy. The main step is a criterion for null sets.
Fix a nonempty relatively compact open set $U$. The invariant finitely
additive measures vanish on the relatively compact $m$-null Borel sets if and
only if there are a finite set $S$ of group elements and $\delta>0$ such that
$\sum_{s\in S}\abs{s_*\nu-\nu}(\cl U)\ge\delta\,\nu(U)$ for every finite
Borel measure $\nu$ singular to $m$. As an application, let two finite
sets of isometries fix two points $p$ and $q$ of a complete connected
Riemannian manifold of dimension at least three, and let each have a spectral gap on
the unit tangent sphere at its fixed point. Then the Riemannian volume is
the only finitely additive measure on the bounded Borel sets invariant
under both sets, up to scaling, unless $q$ is the only point at its
distance from $p$. The manifolds on which such sets exist, with $q$ not
the only point at its distance from $p$, are the two-point homogeneous
spaces. This gives finite sets of isometries which characterize the
standard measures of spheres, Euclidean spaces and hyperbolic spaces on
the Borel sets.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{Use of AI.}
The statements, proofs and text of this paper were produced by frontier AI
models of OpenAI, Anthropic and Google, accessed through Codex, Claude Code
and Antigravity.
Konstantin Slutsky organized and edited this work and claims no mathematical
contributions.
\end{minipage}}
\endgroup
\end{center}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

The Ruziewicz problem asks whether the standard measure of a sphere or of a
Euclidean space is determined, up to scaling, by finite additivity and
invariance under isometries. For finitely additive measures on the Lebesgue
measurable subsets of $\Sph^n$, $n\ge2$, the answer is positive by theorems of
Margulis~\cite{Margulis}, Sullivan~\cite{Sullivan} and
Drinfeld~\cite{Drinfeld}, and Margulis~\cite{MargulisEucl} proved the
analogous theorem for the bounded Lebesgue measurable subsets of $\R^d$,
$d\ge3$. For the circle and the plane the answer is negative by Banach's
construction~\cite{Banach}. For spheres the positive result is proved in two
steps. First, an invariant finitely additive probability measure vanishes on
null sets. This observation of Tarski, see~\cite[p.~122,
footnote~1]{Sullivan}, uses a paradoxical decomposition and arbitrary subsets
of null sets. The measure is therefore an invariant mean on $L^\infty$.
Second, some finite set of rotations has a spectral gap on $L^2$, and this
forces the mean to be integration.

Suppose now that the finitely additive measure is defined only on the Borel
sets. A subset of a null Borel set need not be Borel, so the first step breaks
down, and without it the spectral gap, which concerns functions modulo null
functions, cannot be applied directly. Whether the standard measures are still
unique is the \emph{Borel Ruziewicz problem}~\cite[Question~13.15]{Wagon},
stated for bounded Borel subsets of $\R^d$ by Grabowski, M\'ath\'e and
Pikhurko~\cite[Remark~1.3(iii)]{GMP}. For five classical actions, among them
those of the groups of orientation-preserving isometries of spheres, Euclidean
spaces and hyperbolic spaces, they proved uniqueness for finitely additive
measures which are defined on all relatively compact measurable sets with the
Baire property~\cite[Theorem~1.14]{GMP}, and Mycielski and Tomkowicz~\cite{MT}
gave another proof for spheres and Euclidean spaces. For general Borel
actions, finitely additive and countably additive invariant measures on the
Borel sets can behave differently: Conley, Jackson, Marks, Seward and
Tucker-Drob~\cite[Theorem~1.7]{CJMST} constructed a continuous free action on
a Polish space with an invariant finitely additive probability measure on the
Borel sets and no countably additive one.

We show that for minimal isometric actions of countable groups the answer
is governed by local spectral gap, a condition on square-integrable
functions introduced by Boutonnet, Ioana and Salehi
Golsefidy~\cite{BISG}. We call a finitely additive measure a
\emph{charge}. Let $X$ be a locally compact metric space. A \emph{locally
finite Borel charge} on $X$ is a finitely additive function from the ring
of relatively compact Borel subsets of $X$ to $[0,\infty)$. The invariant
measure is, up to scaling, the only invariant locally finite Borel charge
if and only if the action has local spectral gap. On a connected space, a
finite set of isometries which witnesses local spectral gap on one nonempty
relatively compact open set already suffices for uniqueness.

\subsection{Rigidity and local spectral gap}\label{sec:intro-rigidity}

Let a countable group $\Gamma$ act on $X$ by isometries which preserve a
Radon measure $m$ of full support, and let $B\subseteq X$ be a nonempty
relatively compact open set. The action has \emph{local spectral gap on
$B$} if there are a finite nonempty symmetric set $S\subseteq\Gamma$ and
a constant $C>0$ such that
\begin{equation}\label{eq:intro-local-gap}
 \int_B\abs{u-u_B}^2\,dm\le C\sum_{s\in S}\int_B\abs{u-u\circ s}^2\,dm
 \qquad\text{for every }u\in L^2(m),
\end{equation}
where $u_B$ is the mean of $u$ on $B$. When $X$ is compact and $B=X$, it
is the usual spectral gap. The action is \emph{minimal} if every orbit is
dense.

\getkeytheorem{thm-rigidity}

On a connected space the equivalence holds without the assumption of
minimality. Indeed, each of~(i) and~(ii) then implies minimality by
\cref{prop:minimal}, and~(iii) implies~(ii). Local spectral gap is known for dense
subgroups with algebraic entries of simple Lie groups~\cite{BISG}, for
many dense groups of Euclidean motions~\cite{BI}, and for affine actions
over non-Archimedean local fields~\cite{Orzechowski}. On a compact space
with $m(X)=1$ there is a version for a given finite nonempty symmetric set
$S$ of $m$-preserving isometries: the measure $m$ is the only $S$-invariant
probability charge on the Borel sets if and only if $S$ has a spectral gap
(\cref{cor:compact}).

For finitely additive measures which are assumed to vanish on null sets,
the equivalence with local spectral gap is a theorem of Boutonnet, Ioana
and Salehi Golsefidy~\cite[Theorem~7.6]{BISG}. For probability spaces it
goes back to Rosenblatt~\cite{Rosenblatt1981} and
Schmidt~\cite{Schmidt1981}. For the translation action of a countable
dense subgroup of a locally compact second countable group, local spectral
gap also implies that invariant finitely additive measures defined on all
Haar measurable sets with compact closure vanish on null
sets~\cite[Theorem~D and Proposition~7.8]{BISG}. The proof adapts Tarski's
argument, which uses subsets of null sets that need not be Borel. So the
content of \cref{thm:rigidity} is that on the Borel sets local
spectral gap also excludes the charges which do not vanish on null sets.

\subsection{Null sets}\label{sec:intro-null}

Local spectral gap is a statement about functions modulo null functions,
and a charge which is positive on a null set is invisible to it. We
connect the two through countably additive measures. For a minimal action,
\eqref{eq:intro-local-gap}, applied to densities of measures averaged over
small balls, gives
\begin{equation}\label{eq:intro-measure-gap}
 \nu(B)\le C\sum_{s\in S}\abs{\nu-s_*\nu}(\cl B)
 \qquad\text{for every finite Borel measure }\nu\text{ singular to }m
\end{equation}
(\cref{prop:measure-gap}). Here $s_*\nu$ is the push-forward and
$\abs{\,\cdot\,}$ denotes the variation. So the elements of $S$ move
every singular measure by an amount proportional to its mass on $B$. The
next step holds for
actions by homeomorphisms, without isometries or a spectral gap. Let $m$
be quasi-invariant and finite on compact sets, and let $U$ be a
relatively compact open set whose translates cover $X$. By
\cref{thm:null-local}, every invariant locally finite Borel charge
vanishes on the relatively compact null Borel sets if and only if there
are a finite symmetric set $S\subseteq\Gamma$, a compact set $K$ and
$\delta>0$ with
\begin{equation}\label{eq:intro-null}
 \sum_{s\in S}\abs{s_*\nu-\nu}(K)\ge\delta\,\nu(U)
 \qquad\text{for every finite Borel measure }\nu\text{ singular to }m .
\end{equation}

The proof that~\eqref{eq:intro-null} is sufficient is the main construction of
the paper. We describe its idea when $X$ is compact and $U=K=X$. A
\emph{field} is a family $F=(F_s)_{s\in S}$ of bounded Borel functions on $X$.
We think of $F_s(x)$ as an amount sent from $x$ to $sx$. The \emph{divergence}
\[
 \Div_SF(x)=\sum_{s\in S}\bigl(F_s(x)-F_s(s^{-1}x)\bigr)
\]
is the net amount leaving $x$, and every $S$-invariant charge integrates it to
zero. Hence an $S$-invariant charge vanishes on a Borel set $Y$ if there is a
field whose divergence is at least one on $Y$ and nonnegative elsewhere. The
inequality has to hold at every point, so duality with $L^1(m)$ cannot produce
such a field. If $Q$ is a compact null set, then the Hahn--Banach theorem
and~\eqref{eq:intro-null} for the measures on $Q$ give a continuous field with
large divergence on $Q$, and hence near $Q$. An invariant null Borel set $Y$
is in general not covered by countably many compact null sets, and there need
not be a single continuous field that works on all of $Y$. For example, if $m$
is invariant and nonzero and $Y$ is dense, then the divergence of such a field
would be at least one everywhere, although its integral with respect to $m$ is
zero. We choose at each point one of countably many continuous fields, and the
choice must be Borel and rarely change along the action. To this end we attach
to $Y$ countably many functions $\chi_r\colon X\to[0,1]$ which vary slowly
along $S$, and compare all of them with one threshold $\omega\in[0,1)$, the
same at every point. The indices $r$ with $\chi_r(x)>\omega$ determine a
compact null set containing $x$, and with it one of the continuous fields. For
all but few $\omega$, the points $x$ and $sx$ select the same field. The
average over $\omega$ is a Borel field with the required divergence on all of
$Y$ (\cref{lem:partition,thm:fields}).

\subsection{Two centres}\label{sec:intro-centres}

\Cref{thm:rigidity} reduces uniqueness to an inequality for functions on
one relatively compact open set, which may be chosen as small as we like. We use
this freedom to obtain rigidity from a condition at two points. For a
point $p$ of a Riemannian manifold $X$ let $U_pX$ be the unit sphere of
the tangent space at $p$ with its normalized surface measure. An isometry
which fixes $p$ acts on $U_pX$ through its derivative.

\getkeytheorem{thm-two-centres}

The first condition fails, for example, for two antipodal points of a
round sphere. The idea of the proof is the following. The spectral gap at
$p$ controls a function on a thin annulus about $p$ up to a function of
the distance $r$ to $p$, and the gap at $q$ controls it on a thin annulus
about $q$ up to a function of the distance $t$ to $q$. Near a point where
$r$ and $t$ are independent coordinates, a function of $r$ can be close
to a function of $t$ only if both are close to a constant. So local
spectral gap holds on the union of two annuli through a single such
point (\cref{prop:gluing}), and uniqueness follows from
\cref{thm:rigidity}.

Finite sets with a spectral gap on the unit tangent sphere come from
compact Lie groups. If a compact connected Lie group $K$ acts
transitively by isometries on a compact metric space $Z$, then some
finite subset of $K$ has a spectral gap on $Z$ if and only if the
commutator subgroup $[K,K]$ is still transitive, and this is the case
whenever $Z$ is simply connected (\cref{thm:compact-criterion}). It
follows that the hypotheses of \cref{thm:two-centres} together with its
condition~(1) can be met on a manifold of dimension at least three
exactly when the manifold is two-point homogeneous (\cref{thm:two-point}).

\subsection{The classical geometries}\label{sec:intro-geometries}

For spheres, Euclidean spaces and hyperbolic spaces we obtain the
following. Let $X$ be $\Sph^n$ with $n\ge2$, $\R^d$ with $d\ge3$ or
$\HH^d$ with $d\ge2$, and let $m$ be its standard measure. Some finite set
$S$ of orientation-preserving isometries has the property that every
$S$-invariant locally finite Borel charge on $X$ is a multiple of~$m$. On
$\Sph^n$ the finite sets of rotations with this property are exactly
those with a spectral gap. If the dimension is at least three, we may
prescribe $S=S_p\cup S_q$ as in \cref{thm:two-centres}, for any two
points $p\ne q$ which are not antipodal points of a sphere
(\cref{thm:geometries}). In particular, the answer to the Borel Ruziewicz
problem is positive for these spaces.

The dimension bounds for spheres and Euclidean spaces are sharp. On the
circle and in the plane, Banach constructed invariant finitely additive
measures on all bounded sets which give mass one to a set of Lebesgue
measure zero~\cite[Th\'eor\`emes~II and~IV*, pp.~30 and~32]{Banach}. That
set is contained in a bounded null Borel set, so the restrictions of these
measures to the Borel sets are not multiples of the standard measures.

\subsection{Relation to the work of Li}\label{sec:intro-li}

While we were revising the first version of this paper, a preprint of
Li~\cite{LiEquid} appeared.
Its focus is on equidecompositions. Two Borel sets are \emph{Borel
equidecomposable} if they have finite partitions into Borel pieces such
that corresponding pieces are carried to one another by elements of the
acting group. Li proves that any two bounded Borel subsets of $\R^d$,
$d\ge3$, with nonempty interiors and equal measure are Borel
equidecomposable by orientation-preserving isometries. This answers a
question of Grabowski, M\'ath\'e and Pikhurko~\cite[Section~9]{GMP}. The
same holds for $\Sph^d$ and $\HH^d$ with $d\ge2$, and for relatively
compact sets under two actions which preserve no compatible metric, those of
$\R^2\rtimes\mathrm{SL}_2(\Z)$ on $\R^2$ and of $\mathrm{SL}_2(\R)$ on
$\R^2\setminus\{0\}$. More generally, for each of these actions Li
classifies the relatively compact Borel sets for which finitely many images
under the group cover a nonempty open set. Two such sets are Borel
equidecomposable if and only if they have equal measure. Moreover, one
finite set of motions suffices for all pairs of sets of equal measure which
lie in a fixed compact set and contain balls of a fixed
radius~\cite[Theorems~A and~B]{LiEquid}.

Equidecomposability of all such sets is stronger than uniqueness of
charges. Li deduces that for each of these five actions every locally
finite Borel charge invariant under the full group is a multiple of the
standard measure~\cite[Corollary~2.4]{LiEquid}, which answers the
uniqueness question of~\cite[Section~1.5]{GMP} for all the actions
considered there. For the hyperbolic spaces and for the two actions without
a compatible invariant metric, the uniqueness of Borel charges first appeared
in Li's preprint. Our approach gives the hyperbolic case independently, as a
consequence of local spectral gap, and with a finite set of isometries in
place of the full group. The existence of such a finite set can also be
deduced from Li's Theorem~B. By the argument which proves Corollary~2.4
there, the finitely many motions of Theorem~B determine an invariant charge
on the Borel subsets of a ball up to scaling. If we add finitely many motions
which generate a group with dense orbits, then finitely many translates of
the ball cover any given bounded set, and the charge is determined on all
bounded Borel sets.

The two papers complement each other. Equidecompositions give more
information about the individual sets, and Li's theorems apply to actions
without a compatible invariant metric. The present paper concerns the charges
themselves. It characterizes the minimal isometric actions, and on compact
spaces the finite sets of isometries, for which uniqueness holds. The
proofs below do not use the results of~\cite{LiEquid}.

\subsection{Organization}\label{sec:intro-organization}

\Cref{sec:null} constructs Borel fields on null sets and proves the
criteria for charges to vanish on them. \Cref{sec:rigidity} proves
\cref{thm:rigidity}, and \cref{sec:centres} proves \cref{thm:two-centres}.
\Cref{sec:groups} treats compact groups and two-point homogeneous spaces.
\Cref{sec:geometries} contains the results on dense subgroups of Lie
groups and on the classical geometries.

\section{Charges, fields and null sets}\label{sec:null}

An invariant finitely additive measure may give positive mass to sets
that are null for the measure with which we want to compare it. This
section describes when this does not happen. \Cref{thm:null-local}
characterizes the actions for which every invariant locally finite
charge vanishes on null sets, and \cref{thm:null-global} is the
corresponding statement for probability charges. In both cases the
condition is that countably additive measures singular to the reference
measure are moved by a definite amount. The main step is
\cref{thm:fields}, which turns such a condition into a bounded Borel
field whose divergence is large at every point of an invariant null set.

\subsection{Charges and fields}\label{sec:null-charges}

Throughout the paper $X$ is a metrizable space, $\Bor(X)$ is its Borel
$\sigma$-algebra, and $\Gamma$ is a group acting on $X$ by
homeomorphisms. A subset of $X$ is \emph{relatively compact} if its
closure is compact. We write $\Bb(X)$ for the space of bounded Borel
functions $X\to\R$ with the supremum norm $\norm{\,\cdot\,}_\infty$,
$B_c(X)$ for the space of those $f\in\Bb(X)$ that vanish outside a
compact set, and $C_b(X)$ and $C_c(X)$ for the spaces of continuous
functions in $\Bb(X)$ and in $B_c(X)$. Unless otherwise specified, functions
are real-valued, and the spaces $L^p$ consist of real-valued functions.

Measures are countably additive. Finite Borel measures on $X$ are
regular: the measure of a Borel set is the supremum of the measures of
its closed subsets and the infimum of the measures of the open sets
containing it~\cite[Theorem~17.10]{Kechris1995}.
A measure is \emph{supported on} a Borel set if the complement of the
set is null, and two Borel measures are \emph{singular} if one of them
is supported on a null set of the other. For a finite signed Borel
measure $\eta$ let $\abs\eta$ be its variation and
$\norm\eta=\abs\eta(X)$. For $g\in\Gamma$ let
$g_*\eta(A)=\eta(g^{-1}A)$, so that $\int f\,d(g_*\eta)=\int f\circ g\,d\eta$
and $\abs{g_*\eta}=g_*\abs\eta$. A Borel measure $m$ on $X$ is
\emph{quasi-invariant} if $m(gA)=0$ whenever $m(A)=0$ and $g\in\Gamma$.
A set $S\subseteq\Gamma$ is \emph{symmetric} if $S=S^{-1}$, and
$\langle S\rangle$ is the subgroup generated by $S$.

\begin{definition}[label=def:charge, name={Charges}]
A \emph{locally finite Borel charge} on $X$ is a function $\mu$ from the
relatively compact Borel subsets of $X$ to $[0,\infty)$ such that
$\mu(A\cup B)=\mu(A)+\mu(B)$ for all disjoint $A$ and $B$. A
\emph{probability charge} on $\Bor(X)$ is a function
$\mu\colon\Bor(X)\to[0,1]$ with the same property and $\mu(X)=1$. A
charge $\mu$ of either kind is \emph{$S$-invariant}, for
$S\subseteq\Gamma$, if $\mu(sA)=\mu(A)$ for all $s\in S$ and all $A$ in
the domain of $\mu$.
\end{definition}

If $X$ is compact, then a nonzero locally finite Borel charge is a positive
multiple of a probability charge on $\Bor(X)$. By uniform approximation with
simple functions, a probability charge $\mu$ on $\Bor(X)$ extends uniquely to
a positive linear functional on $\Bb(X)$ with $\mu(\ind_A)=\mu(A)$. A locally
finite Borel charge extends in the same way to a positive linear functional on
$B_c(X)$, where the simple functions are taken to vanish outside a fixed
compact set. We denote the integral by $\mu(f)$. By positivity,
\begin{equation}\label{eq:integral-bound}
 \abs{\mu(f)}\le\norm f_\infty\,\mu(\{f\ne0\}),
\end{equation}
and if $\mu$ is $S$-invariant, then $\mu(f\circ s^{-1})=\mu(f)$ for $s\in S$,
because $\ind_A\circ s^{-1}=\ind_{sA}$.

\begin{definition}[label=def:field, name={Fields, divergence, certificates}]
Let $S\subseteq\Gamma$ be a finite nonempty symmetric set. A
\emph{field} is a family $F=(F_s)_{s\in S}$ of bounded Borel functions
on $X$, and its \emph{divergence} is the function
\[
 \Div_SF(x)=\sum_{s\in S}\bigl(F_s(x)-F_s(s^{-1}x)\bigr)
 \qquad(x\in X).
\]
A \emph{certificate} for a Borel set $Y\subseteq X$ is a field $F$ with
$\Div_SF(x)\ge\ind_Y(x)$ for every $x\in X$.
\end{definition}

One may think of $F_s(x)$ as an amount sent from $x$ to $sx$, so that
$\Div_SF(x)$ is the amount sent from $x$ minus the amount received by
$x$. Certificates are Borel counterparts of the bounded flows of bounded
propagation by which Block and
Weinberger~\cite[Theorem~3.1]{BlockWeinberger} characterize nonamenability
of discrete metric spaces of bounded geometry.

\begin{lemma}[label=lem:div-zero, name={Divergences integrate to zero}]
Let $F$ be a field and let $\mu$ be an $S$-invariant charge. If $\mu$ is
a probability charge on $\Bor(X)$, or if $\mu$ is a locally finite Borel
charge and every $F_s$ vanishes outside a compact set, then
$\mu(\Div_SF)=0$. In particular, an $S$-invariant probability charge
vanishes on every Borel set that has a certificate.
\end{lemma}

\begin{proof}
We have $\mu(F_s\circ s^{-1})=\mu(F_s)$ for every $s\in S$. If $F$ is a
certificate for $Y$, then $\mu(Y)\le\mu(\Div_SF)=0$ by positivity.
\end{proof}

A charge may be positive on sets that are null for every measure under
consideration. This is why the inequality in the definition of a
certificate is required at every point, with no exceptional set.

\subsection{Borel fields on null sets}\label{sec:null-fields}

The following theorem produces such inequalities. Its hypothesis
concerns only countably additive measures supported on compact null
sets.

\begin{theorem}[label=thm:fields, name={Borel fields on null sets}]
Let a countable group $\Gamma$ act on a metrizable space $X$ by
homeomorphisms, let $S\subseteq\Gamma$ be a finite nonempty symmetric
set, and let $m$ be a Borel measure on $X$ which is finite on compact
sets. Let $\phi,\psi\in C_b(X)$ with $\psi\ge0$ be such that
\begin{equation}\label{eq:fields-hyp}
 \int\phi\,d\nu\le\sum_{s\in S}\int\psi\,d\abs{s_*\nu-\nu}
\end{equation}
for every Borel probability measure $\nu$ supported on a compact
$m$-null set. Let $Y$ be an $\langle S\rangle$-invariant $m$-null Borel
set contained in a countable union of compact sets, and let $\eps>0$.
Then there is a field $F=(F_s)_{s\in S}$ such that $F_s=0$ outside $Y$
and $\abs{F_s}\le\psi\circ s$ for every $s\in S$, and
\begin{equation}\label{eq:fields}
 \Div_SF(x)\ge\bigl(\phi(x)-\eps-\eps\,\psi(x)\bigr)\ind_Y(x)
 \qquad\text{for every }x\in X.
\end{equation}
\end{theorem}

The bound $\abs{F_s}\le\psi\circ s$ means that every incoming term at $x$
satisfies $\abs{F_s(s^{-1}x)}\le\psi(x)$. Thus, when we average fields with
weights which depend on the point, it suffices to control the change of the
weights along each edge from $x$ to $sx$.

The idea of the proof is as follows. For a single compact null set $Q$, duality turns
\eqref{eq:fields-hyp} into a continuous field with large divergence on
$Q$, and hence on a neighbourhood of $Q$. The set $Y$ need not lie in a
compact null set, and the continuous fields obtained for different
compact null sets are unrelated. We therefore let each point $x\in Y$
choose one of countably many such fields at random, by comparing a
threshold $\omega\in[0,1)$ with a sequence of functions which vary slowly
along $S$. The points $x$ and $sx$ then make the same choice with
probability close to one, and averaging over $\omega$ pastes the
continuous fields into one Borel field with a small error.

The functions are built from compact sets of small measure that cover
every point of $Y$ infinitely often. In the next lemma the measures are
allowed to vary with the index because each set will be enlarged by its
own number of translations.

\begin{lemma}[label=lem:covers, name={Compact covers}]
Let $Y\subseteq X$ be a Borel set contained in a countable union of
compact sets. For $r\ge1$ let $m_r$ be a Borel measure on $X$ which is
finite on compact sets and satisfies $m_r(Y)=0$, and let $\eps_r>0$. Then
there are compact sets $C_r\subseteq X$ with $m_r(C_r)\le\eps_r$ such
that every point of $Y$ belongs to $C_r$ for infinitely many $r$.
\end{lemma}

\begin{proof}
Choose compact sets $X_1\subseteq X_2\subseteq\cdots$ whose union
contains $Y$, and reindex the measures and the numbers $\eps_r$ by pairs
$(j,i)$ with $j\ge1$ and $i\ge0$. Fix $j$. By regularity there is a
relatively open subset $U_j$ of $X_j$ with $Y\cap X_j\subseteq U_j$ and
$m_{j,0}(U_j)\le\eps_{j,0}$. Let $d_j\colon X_j\to[0,1]$ be a continuous
function that is positive exactly on $U_j$. The sets
$\{0<d_j\le a\}$ decrease to the empty set as $a\to0$, and the measures
$m_{j,i}$ are finite on $X_j$. So there are numbers
$a_1>a_2>\cdots$ tending to $0$ with
$m_{j,i}(\{0<d_j\le a_i\})\le\eps_{j,i}$ for $i\ge1$. The compact sets
\[
 C_{j,0}=\{d_j\ge a_1\}\qquad\text{and}\qquad
 C_{j,i}=\{a_{i+1}\le d_j\le a_i\}\quad(i\ge1)
\]
satisfy $m_{j,i}(C_{j,i})\le\eps_{j,i}$ for all $i\ge0$, and their union
is $U_j$. A point $x\in Y$ lies in $X_j$, hence in $U_j$, for all large
$j$, and for each such $j$ it lies in some $C_{j,i}$.
\end{proof}

The next lemma is the central construction. In the proof of
\cref{thm:fields} the members of $\mathcal O$ are the open sets on which
the divergence of some continuous field is large.

\begin{lemma}[label=lem:partition, name={Almost invariant partition of unity}]
Let $X$, $\Gamma$, $S$, $m$ and $Y$ be as in \cref{thm:fields}, and let
$\mathcal O$ be a family of open subsets of $X$ such that every compact
$m$-null subset of $X$ is contained in a member of $\mathcal O$. Then for
every $\eps>0$ there are a countable set $\mathcal J$, sets
$O_J\in\mathcal O$ and Borel functions $p_J\colon X\to[0,1]$, for
$J\in\mathcal J$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{J\in\mathcal J}p_J=\ind_Y$.
\item $p_J(x)=0$ whenever $J\in\mathcal J$ and $x\notin O_J$.
\item $\sum_{J\in\mathcal J}\abs{p_J(sx)-p_J(x)}\le\eps$ for every
$x\in X$ and every $s\in S$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Slowly varying functions.} For $k\ge0$ let $S^{(k)}\subseteq\Gamma$
be the set of products of at most $k$ elements of $S$, with
$S^{(0)}=\{1\}$, and for $A\subseteq X$ put
$S^{(k)}A=\bigcup_{g\in S^{(k)}}gA$. Choose integers $\ell_r\ge1$ with
$\sum_{r\ge1}2/\ell_r\le\eps$. The Borel measures
$m_r(A)=\sum_{g\in S^{(\ell_r)}}m(gA)$ are finite on compact sets and
vanish on $Y$, because $Y$ is $\langle S\rangle$-invariant. By
\cref{lem:covers} there are compact sets $C_r$ with
$m_r(C_r)\le2^{-r}$ such that every point of $Y$ lies in infinitely many
of them. Put
\[
 E_r=S^{(\ell_r)}C_r\qquad\text{and}\qquad
 \chi_r=\frac1{\ell_r}\sum_{k=0}^{\ell_r-1}\ind_{S^{(k)}C_r} .
\]
The set $E_r$ is compact, and $m(E_r)\le m_r(C_r)\le2^{-r}$. The Borel
function $\chi_r$ takes values in $[0,1]$, equals $1$ on $C_r$ and
vanishes outside $E_r$. Moreover
\begin{equation}\label{eq:null-chi}
 \abs{\chi_r(sx)-\chi_r(x)}\le\frac1{\ell_r}
 \qquad\text{for all }x\in X\text{ and }s\in S .
\end{equation}
Indeed, $sx\in S^{(k)}C_r$ implies $x\in S^{(k+1)}C_r$, so
$\ell_r\chi_r(sx)\le\sum_{k=1}^{\ell_r}\ind_{S^{(k)}C_r}(x)\le\ell_r\chi_r(x)+1$,
and the same argument applies to $sx$ and $s^{-1}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.6cm,font=\small,>=Latex]
 \fill[blue!8] (1.5,-0.35) rectangle (12.5,4.35);
 \fill[blue!25] (5.5,-0.35) rectangle (8.5,4.35);
 \node[blue!60!black,anchor=south] at (7,4.35) {$C_r$};
 \node[blue!50!black,anchor=south] at (2.6,4.35) {$E_r$};
 \draw[->] (-0.3,0)--(16,0);
 \draw[->] (0,-0.3)--(0,5) node[left] {$\chi_r$};
 \draw[dashed] (-0.1,4)--(15.6,4) node[right] {$1$};
 \draw[black!60] (0,0)--(2,0)--(3,1)--(4,2)--(5,3)--(6,4)--(8,4)--(9,3)--(10,2)--(11,1)--(12,0)--(15,0);
 \foreach \x/\y in {0/0,1/0,2/0,3/1,4/2,5/3,6/4,7/4,8/4,9/3,10/2,11/1,12/0,13/0,14/0,15/0}
   {\fill (\x,\y) circle (2pt);}
 \draw[red!70!black,thick] (-0.1,1.5)--(15.6,1.5) node[right] {$\omega$};
 \draw[red!70!black] (3,1) circle (4.5pt) (4,2) circle (4.5pt);
 \node[anchor=north] at (4,-0.1) {$sx$};
 \node[anchor=north] at (3,-0.1) {$x$};
\end{tikzpicture}
\caption{The function $\chi_r$ along a sequence of points, each the image
of the previous one under an element of $S$ (here $\ell_r=4$). The
threshold $\omega$ separates $x$ from $sx$ with probability at most
$1/\ell_r$.}
\label{fig:null-threshold}
\end{figure}

\emph{The random choice.} Call a finite nonempty set $J$ of positive
integers \emph{good} if $E_J=\bigcap_{r\in J}E_r$ is contained in a
member of $\mathcal O$, and fix such a member $O_J$. Let $\mathcal J$ be the countable set of
all good sets. For $x\in X$ and $\omega\in[0,1)$ let
\[
 R(x,\omega)=\{r\ge1:\chi_r(x)>\omega\}
\]
(see \cref{fig:null-threshold}). If $R(x,\omega)\cap\{1,\dots,n\}$ is
good for some $n$, let $J(x,\omega)$ be this set for the least such $n$.
Then $n\in J(x,\omega)$ by the minimality of $n$, so that
$n=\max J(x,\omega)$. For $J\in\mathcal J$ let
\[
 p_J(x)=\ind_Y(x)\,\mathrm{Leb}\bigl(\{\omega\in[0,1):J(x,\omega)=J\}\bigr),
\]
where $\mathrm{Leb}$ is Lebesgue measure. Whether $J(x,\omega)=J$ holds
depends only on $\omega$ and on the numbers $\chi_r(x)$ with
$r\le\max J$. These are finitely many Borel functions of $x$ with finitely
many values, so $p_J$ is a Borel function, and the set of $\omega$ in its
definition is empty or an interval.

\emph{Proof of \textup{(b)}.} If $p_J(x)>0$, then $J(x,\omega)=J$ for
some $\omega$. Hence $\chi_r(x)>0$ for every $r\in J$, and
$x\in E_J\subseteq O_J$.

\emph{Proof of \textup{(a)}.} Let $x\in Y$. We show that $J(x,\omega)$ is
defined for every $\omega\in[0,1)$. Then the sets
$\{\omega:J(x,\omega)=J\}$, $J\in\mathcal J$, partition $[0,1)$, and (a)
follows. The set $R=R(x,\omega)$ is infinite, because $\chi_r(x)=1$
whenever $x\in C_r$. Since $m(E_r)\le2^{-r}$, the compact set
$Q=\bigcap_{r\in R}E_r$ is $m$-null, and it is contained in some
$O\in\mathcal O$. For $n\ge\min R$ the compact sets
$\bigcap_{r\in R,\,r\le n}E_r\setminus O$ decrease to
$Q\setminus O=\varnothing$ as $n$ grows. So one of them is empty, and
$R\cap\{1,\dots,n\}$ is good for the corresponding $n$.

\emph{Proof of \textup{(c)}.} Since $Y$ is invariant, we may assume that
$x$ and $sx$ belong to $Y$. If $J(sx,\omega)\ne J(x,\omega)$, then some
$r$ belongs to exactly one of the sets $R(sx,\omega)$ and $R(x,\omega)$,
that is, $\omega$ lies between $\chi_r(x)$ and $\chi_r(sx)$. By
\eqref{eq:null-chi} this happens for a set of $\omega$ of measure at most
$1/\ell_r$. Hence
\[
 \sum_{J\in\mathcal J}\abs{p_J(sx)-p_J(x)}
 \le2\,\mathrm{Leb}\bigl(\{\omega:J(sx,\omega)\ne J(x,\omega)\}\bigr)
 \le\sum_{r\ge1}\frac2{\ell_r}\le\eps .\qedhere
\]
\end{proof}

Averaging over a threshold is also the idea of Namioka's
proof~\cite{Namioka} of F{\o}lner's condition, which passes from almost
invariant functions to almost invariant sets.

\begin{proof}[Proof of \cref{thm:fields}]
Let $\mathcal F$ be the set of continuous fields $F$ with
$\abs{F_s}\le\psi\circ s$ for every $s\in S$, and for $F\in\mathcal F$
let $O_F$ be the open set $\{x\in X:\Div_SF(x)>\phi(x)-\eps\}$.

\begin{claim}
Every compact $m$-null set $Q\subseteq X$ is contained in $O_F$ for some
$F\in\mathcal F$.
\end{claim}

\begin{claimproof}
Let $Q$ be nonempty. The restrictions to $Q$ of the functions $\Div_SF$
with $F\in\mathcal F$ form a convex set $\mathcal A\subseteq C_b(Q)$. The
set $\mathcal P$ of those $v\in C_b(Q)$ with $v>\phi-\eps$ on $Q$ is
convex, open and nonempty. Suppose that $\mathcal A$ and $\mathcal P$ are
disjoint. By the Hahn--Banach theorem there are a nonzero continuous
linear functional $\Lambda$ on $C_b(Q)$ and $t\in\R$ with
$\Lambda(u)\le t\le\Lambda(v)$ for all $u\in\mathcal A$ and
$v\in\mathcal P$. Since $\mathcal P$ is closed under adding nonnegative
functions, $\Lambda$ is positive. By the Riesz representation theorem we
may assume, after scaling, that $\Lambda$ is the integral against a Borel
probability measure $\nu$ on $Q$. The functions $\phi-\eps+\tau$ with
$\tau>0$ belong to $\mathcal P$, so
\begin{equation}\label{eq:fields-separation}
 \int\Div_SF\,d\nu\le\int\phi\,d\nu-\eps
 \qquad\text{for every }F\in\mathcal F .
\end{equation}
Write $F_s=g_s\circ s$. As $F$ ranges over $\mathcal F$, the $g_s$ range
independently over the continuous functions with $\abs{g_s}\le\psi$, and
$\Div_SF=\sum_{s\in S}(g_s\circ s-g_s)$ gives
\[
 \int\Div_SF\,d\nu=\sum_{s\in S}\int g_s\,d(s_*\nu-\nu).
\]
For a finite signed Borel measure $\eta$ on $X$, the supremum of
$\int g\,d\eta$ over continuous $g$ with $\abs g\le\psi$ is
$\int\psi\,d\abs\eta$. This follows from a Hahn decomposition, regularity
and Urysohn's lemma. So the supremum of the left side of
\eqref{eq:fields-separation} over $F\in\mathcal F$ is
$\sum_{s\in S}\int\psi\,d\abs{s_*\nu-\nu}$, which is at least
$\int\phi\,d\nu$ by \eqref{eq:fields-hyp}. This is a contradiction.
\end{claimproof}

By the claim, \cref{lem:partition} applies to the family
$\mathcal O=\{O_F:F\in\mathcal F\}$ and to $\eps/\abs S$ in place of
$\eps$. Let $\mathcal J$, $O_J$ and $p_J$ be as in that lemma, choose
$F^J\in\mathcal F$ with $O_J=O_{F^J}$, and put
\[
 F_s=\sum_{J\in\mathcal J}p_J\,F^J_s\qquad(s\in S).
\]
Since $\abs{F^J_s}\le\psi\circ s$ and $\sum_Jp_J=\ind_Y$, these series
converge absolutely to Borel functions which vanish outside $Y$ and
satisfy $\abs{F_s}\le\psi\circ s$. If $x\notin Y$, then
$s^{-1}x\notin Y$ for $s\in S$, and both sides of \eqref{eq:fields} are
zero. Let $x\in Y$. Then
\[
 \Div_SF(x)=\sum_{J\in\mathcal J}p_J(x)\,\Div_SF^J(x)
 +\sum_{s\in S}\sum_{J\in\mathcal J}
 \bigl(p_J(x)-p_J(s^{-1}x)\bigr)F^J_s(s^{-1}x).
\]
If $p_J(x)>0$, then $x\in O_{F^J}$ by \cref{lem:partition}(b), so the first
sum is at least $\phi(x)-\eps$. We have $\abs{F^J_s(s^{-1}x)}\le\psi(x)$,
so by \cref{lem:partition}(c) the second sum is at least
$-\abs S\cdot(\eps/\abs S)\,\psi(x)=-\eps\,\psi(x)$.
\end{proof}

\subsection{The null criteria}\label{sec:null-criteria}

We first treat locally finite charges, under the assumption that the
translates of one relatively compact open set cover the space. For a
minimal action on a locally compact space, every nonempty relatively
compact open set has this property.

\begin{theorem}[label=thm:null-local, name={Local null criterion}, store=thm-null-local]
Let a countable group $\Gamma$ act on a metrizable space $X$ by
homeomorphisms, and let $m$ be a quasi-invariant Borel measure on $X$
which is finite on compact sets. Let $U\subseteq X$ be a nonempty
relatively compact open set with $\Gamma U=X$. The following are
equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every $\Gamma$-invariant locally finite Borel charge on $X$
vanishes on all relatively compact $m$-null Borel sets.
\item There are a finite nonempty symmetric set $S\subseteq\Gamma$, a
compact set $K\subseteq X$ and $\delta>0$ such that
\begin{equation}\label{eq:null-local-gap}
 \sum_{s\in S}\abs{s_*\nu-\nu}(K)\ge\delta\,\nu(U)
\end{equation}
for every finite Borel measure $\nu$ on $X$ which is singular to~$m$.
\end{enumerate}
If these conditions hold, then \textup{(2)} holds with $K=\cl U$ and some
$S$ and $\delta$. If in addition $\Gamma$ is generated by a finite
nonempty symmetric set $S_0$, then \textup{(2)} holds with $S=S_0$ and
some $K$ and $\delta$.
\end{theorem}

\begin{proof}
\emph{\textup{(2)} implies \textup{(1)}.} Let $S$, $K$ and $\delta$ be as
in~(2), let $\mu$ be a $\Gamma$-invariant locally finite Borel charge,
and let $N$ be a relatively compact $m$-null Borel set. The set
$Y=\Gamma N$ is a $\Gamma$-invariant $m$-null Borel set, and it is
contained in the union of the compact sets $g\cl N$, $g\in\Gamma$.

Let $\phi\in C_c(X)$ vanish outside $U$ and take values in $[0,1]$. We
show that $\mu(\phi\ind_Y)=0$. The space $X$ is locally compact, because
the sets $gU$ cover it. So there is a function $\psi_0\in C_c(X)$ with
$\psi_0\ge\ind_K$, and for $\psi=\delta^{-1}\psi_0$ and every finite Borel
measure $\nu$ singular to $m$,
\[
 \int\phi\,d\nu\le\nu(U)\le\frac1\delta\sum_{s\in S}\abs{s_*\nu-\nu}(K)
 \le\sum_{s\in S}\int\psi\,d\abs{s_*\nu-\nu}.
\]
Let $L$ be a compact set outside which $\phi$ and $\psi$ vanish, and let
$K_1=L\cup\bigcup_{s\in S}sL$. For $\eps>0$ let $F$ be the field given by
\cref{thm:fields}. Since $\abs{F_s}\le\psi\circ s$, the functions $F_s$
vanish outside $s^{-1}L$ and the functions $F_s\circ s^{-1}$ vanish
outside $L$. So these functions, $\Div_SF$ and $\phi$ all vanish outside
the compact set $K_1$, which does not depend on $\eps$, and
\eqref{eq:fields} gives
\[
 \Div_SF\ge\phi\ind_Y-\eps\bigl(1+\norm\psi_\infty\bigr)\ind_{K_1}.
\]
Integrating against $\mu$ and using \cref{lem:div-zero}, we get
$\mu(\phi\ind_Y)\le\eps(1+\norm\psi_\infty)\mu(K_1)$ for every $\eps>0$,
and hence $\mu(\phi\ind_Y)=0$.

Every point of $U$ has an open neighbourhood on which some $\phi$ as
above equals $1$. Since $\Gamma U=X$, the compact set $\cl N$ is covered
by finitely many translates $g_iV_i$ of such neighbourhoods. Then
$\mu(N\cap g_iV_i)=\mu(g_i^{-1}N\cap V_i)\le\mu(Y\cap V_i)=0$ for
every $i$, and $\mu(N)=0$.

\emph{\textup{(1)} implies \textup{(2)} with $K=\cl U$.} Suppose that
\textup{(2)} fails for $K=\cl U$ and all $S$ and $\delta$. Let
$S_1\subseteq S_2\subseteq\cdots$ be finite nonempty symmetric sets with
union $\Gamma$. For every $n\ge1$ there is a finite Borel measure
$\nu_n$, supported on an $m$-null Borel set $N_n$, with
\[
 \nu_n(U)=1\qquad\text{and}\qquad
 \sum_{s\in S_n}\abs{s_*\nu_n-\nu_n}(\cl U)<\frac1n .
\]
Let $g,h\in\Gamma$. For all large $n$ we have
$\nu_n(hU)=(h^{-1})_*\nu_n(U)\le1+1/n$ and
\begin{align*}
 \abs{g_*\nu_n-\nu_n}(hU)
 &=\abs{(h^{-1}g)_*\nu_n-(h^{-1})_*\nu_n}(U)\\
 &\le\abs{(h^{-1}g)_*\nu_n-\nu_n}(U)+\abs{(h^{-1})_*\nu_n-\nu_n}(U)
 \le\frac2n .
\end{align*}
Every relatively compact Borel set $E$ is covered by finitely many translates
of $U$. So the numbers $\nu_n(E)$ are bounded for large $n$, and
$\abs{g_*\nu_n-\nu_n}(E)\to0$ for every $g\in\Gamma$. Fix a nonprincipal
ultrafilter $\mathfrak u$ on the positive integers. Then
$\mu(E)=\lim_{n\to\mathfrak u}\nu_n(E)$ defines a $\Gamma$-invariant
locally finite Borel charge. The set $N=U\cap\bigcup_nN_n$ is $m$-null
and relatively compact, and $\nu_n(N)=\nu_n(U)=1$ for every $n$. Hence
$\mu(N)=1$, and \textup{(1)} fails.

\emph{Generators.} Suppose that \textup{(2)} holds with $S$, $K$ and
$\delta$. Write $g\in S$ as a product $a_1\cdots a_\ell$ of elements
of $S_0$, and let $h_j=a_1\cdots a_{j-1}$. Then
$g_*\nu-\nu=\sum_{j=1}^\ell(h_j)_*\bigl((a_j)_*\nu-\nu\bigr)$, and so
\begin{equation}\label{eq:null-words}
 \abs{g_*\nu-\nu}(K)\le\sum_{j=1}^\ell\abs{(a_j)_*\nu-\nu}(h_j^{-1}K).
\end{equation}
Let $K_0$ be the union of the finitely many compact sets $h_j^{-1}K$
arising from the elements $g\in S$. Summing \eqref{eq:null-words} over $g\in S$
shows that \textup{(2)} holds with $S_0$, $K_0$ and a smaller constant.
\end{proof}

For probability charges no covering hypothesis is needed, and
\cref{thm:fields} with constant functions gives certificates with an
explicit bound.

\begin{theorem}[label=thm:null-global, name={Global null criterion}, store=thm-null-global]
Let a countable group $\Gamma$ act on a $\sigma$-compact metrizable space
$X$ by homeomorphisms, and let $m$ be a quasi-invariant Borel measure on
$X$ which is finite on compact sets. The following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every $\Gamma$-invariant probability charge on $\Bor(X)$ vanishes
on all $m$-null Borel sets.
\item There are a finite nonempty symmetric set $S\subseteq\Gamma$ and
$\delta>0$ such that
\begin{equation}\label{eq:null-global-gap}
 \sum_{s\in S}\norm{s_*\nu-\nu}\ge\delta
\end{equation}
for every Borel probability measure $\nu$ on $X$ which is singular
to~$m$.
\end{enumerate}
If \textup{(2)} holds with $S$ and $\delta$, then for every $\eps>0$ every
$\langle S\rangle$-invariant $m$-null Borel set $Y\subseteq X$ has a
certificate $F=(F_s)_{s\in S}$ with $F_s=0$ outside $Y$ and
$\abs{F_s}\le(1+\eps)/\delta$. If $\Gamma$ is generated by a finite
nonempty symmetric set $S_0$ and \textup{(2)} holds, then it holds with
$S=S_0$ and some $\delta$.
\end{theorem}

\begin{proof}
Suppose that \textup{(2)} holds with $S$ and $\delta$. Then
\eqref{eq:fields-hyp} holds with $\phi=1$ and $\psi=1/\delta$. For
$\tau>0$ with $\tau(1+1/\delta)<1$, \cref{thm:fields} gives a field $F'$
with $F'_s=0$ outside $Y$, $\abs{F'_s}\le1/\delta$ and
$\Div_SF'\ge\bigl(1-\tau(1+1/\delta)\bigr)\ind_Y$. Dividing $F'$ by
$1-\tau(1+1/\delta)$ and taking $\tau$ small, we obtain the certificate.
If $N$ is an $m$-null Borel set, then so is $\Gamma N$, and
\cref{lem:div-zero} gives $\mu(N)\le\mu(\Gamma N)=0$ for every
$\Gamma$-invariant probability charge $\mu$ on $\Bor(X)$.

The remaining assertions are proved as in \cref{thm:null-local}. If
\textup{(2)} fails, there are Borel probability measures $\nu_n$,
supported on $m$-null Borel sets $N_n$, with
$\sum_{s\in S_n}\norm{s_*\nu_n-\nu_n}<1/n$, and
$\mu(A)=\lim_{n\to\mathfrak u}\nu_n(A)$ is a $\Gamma$-invariant
probability charge on $\Bor(X)$ with $\mu\bigl(\bigcup_nN_n\bigr)=1$. The
statement on generators follows from \eqref{eq:null-words} with $X$ in
place of $K$.
\end{proof}

\section{Local spectral gap and rigidity}\label{sec:rigidity}

The main result of this section is \cref{thm:rigidity}: for a minimal
isometric action preserving a Radon measure $m$ of full support, the
invariant locally finite Borel charges are the multiples of $m$ exactly
when the action has local spectral gap. For compact spaces this becomes
an equivalence between the spectral gap of a finite set of isometries
and the uniqueness of the invariant probability charge
(\cref{cor:compact}). The link with \cref{sec:null} is
\cref{prop:measure-gap}, which transfers local spectral gap from
square-integrable functions to measures singular to $m$.

Throughout this section, $X$ is a nonempty locally compact metric space
with metric $\rho$, $m$ is a Radon measure on $X$ of full support, and a
countable group $\Gamma$ acts on $X$ by $m$-preserving isometries. Thus
$m$ is finite on compact sets and positive on nonempty open sets.

\subsection{Local spectral gap}\label{sec:rig-definitions}

\begin{definition}[label=def:spectral-gap, name={Spectral gap}]
Let $m$ be a Borel probability measure on a metrizable space $X$, and let
$S$ be a finite nonempty symmetric set of $m$-preserving homeomorphisms
of $X$. The system $(X,S,m)$ has a \emph{spectral gap} if there is
$\kappa>0$ such that
\begin{equation}\label{eq:rig-spectral-gap}
 \max_{s\in S}\norm{u\circ s^{-1}-u}_{L^2(m)}
 \ge\kappa\,\Bigl\lVert u-\int_Xu\,dm\Bigr\rVert_{L^2(m)}
 \qquad\text{for every }u\in L^2(m).
\end{equation}
\end{definition}

If $m$ is infinite, one compares a function with its mean on a set of
finite measure. For a nonempty relatively compact open set $B\subseteq X$
and a Borel function $u$ which is $m$-integrable on $B$, let
$u_B=m(B)^{-1}\int_Bu\,dm$ be the \emph{mean} of $u$ on $B$.

\begin{definition}[label=def:local-gap, name={Local spectral gap}]
Let $X$, $m$ and $\Gamma$ be as above, let $B\subseteq X$ be a nonempty
relatively compact open set, let $S\subseteq\Gamma$ be a finite nonempty
symmetric set, and let $C>0$. The action has \emph{local spectral gap on
$B$ with $S$ and $C$} if
\begin{equation}\label{eq:rig-local-gap}
 \int_B\abs{u-u_B}^2\,dm
 \le C\sum_{s\in S}\int_B\abs{u-u\circ s}^2\,dm
 \qquad\text{for every }u\in L^2(m).
\end{equation}
It has \emph{local spectral gap on $B$} if this holds for some $S$ and
$C$, and \emph{local spectral gap on $B$ with $S$} if it holds for this
$S$ and some $C$.
\end{definition}

Inequality \eqref{eq:rig-local-gap} involves only the values of $u$ on
the relatively compact set $B\cup SB$, where $SB=\bigcup_{s\in S}sB$. It
therefore holds for every Borel function which is square integrable on
$B\cup SB$, and in particular for bounded Borel functions. Since $S$ is
symmetric, $u\circ s$ may be replaced by $u\circ s^{-1}$. If $X$ is
compact and $m$ is a probability measure, then $(X,S,m)$ has a spectral
gap if and only if the action has local spectral gap on $B=X$ with $S$.
Local spectral gap was introduced by Boutonnet, Ioana and Salehi
Golsefidy~\cite[Definition~1.2]{BISG}, who require a finite set
$S_0\subseteq\Gamma$ and $C_0>0$ with
$\norm w_{L^2(B)}\le C_0\sum_{g\in S_0}\norm{w\circ g^{-1}-w}_{L^2(B)}$
for all complex-valued $w\in L^2(m)$ of mean zero on $B$. The two definitions are
equivalent for every $B$. If their condition holds, we apply it to
$w=(u-u_B)\ind_{B\cup SB}$ with $S=S_0\cup S_0^{-1}\cup\{1\}$ and use the
Cauchy--Schwarz inequality for the sum. Conversely, we apply
\eqref{eq:rig-local-gap} to the real and imaginary parts of $w$ and take
$S_0=S$.

The action is \emph{minimal} if every orbit is dense.

\begin{theorem}[label=thm:rigidity, store=thm-rigidity, name={Rigidity}]
Let $X$ be a nonempty locally compact metric space, let $m$ be a Radon
measure on $X$ of full support, and let a countable group $\Gamma$ act
minimally on $X$ by $m$-preserving isometries. The following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:rig-rigid} Every $\Gamma$-invariant locally finite Borel
charge on $X$ is a scalar multiple of $m$.
\item\label{it:rig-some} The action has local spectral gap on some
nonempty relatively compact open set.
\item\label{it:rig-every} The action has local spectral gap on every
nonempty relatively compact open set.
\end{enumerate}
\end{theorem}

The implication from~\ref{it:rig-rigid} to~\ref{it:rig-every} will be
deduced from \cite[Theorem~7.6]{BISG}. In the proof
that~\ref{it:rig-some} implies~\ref{it:rig-rigid} we use divergences
twice. At first a charge may give positive mass to a null set, so we need
the \emph{pointwise} bound of \cref{thm:fields}. By
\cref{prop:measure-gap,thm:null-local} it implies that the charge vanishes
on the relatively compact null Borel sets. We can then integrate the
\emph{almost everywhere} identity of \cref{lem:divergence-solution}
against the charge, and this determines its values on subsets of $B$.

\subsection{Minimality and exhaustion}\label{sec:rig-minimal}

If the action is minimal and $V\subseteq X$ is a nonempty relatively
compact open set, then $\Gamma V=X$, since every orbit meets $V$. So $X$ is
$\sigma$-compact and separable, and $m$ is $\sigma$-finite. The next
proposition shows that minimality is necessary for rigidity and that on
a connected space it follows from local spectral gap.

\begin{proposition}[label=prop:minimal, name={Minimality}]
Let $X$, $m$ and $\Gamma$ be as at the beginning of this section.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that the action has local spectral gap on $B$ with $S$, and
put $\Lambda=\langle S\rangle$. Then $\Lambda B$ is closed and open in
$X$, and every $\Lambda$-orbit in $\Lambda B$ is dense in $\Lambda B$. In
particular, if $X$ is connected or $B=X$, then $\Lambda$ acts minimally
on $X$, and so does $\Gamma$.
\item If every $\Gamma$-invariant locally finite Borel charge on $X$ is a
scalar multiple of $m$, then $\Gamma$ acts minimally on $X$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $x\in B$ and $Y=\cl{\Lambda x}$. The function
$u=\min\{1,\rho(\,\cdot\,,Y)\}$ is continuous and $\Lambda$-invariant, so
the right side of \eqref{eq:rig-local-gap} vanishes and $u$ is constant
almost everywhere on $B$. By continuity and full support it is constant
on $B$, and $u(x)=0$. Hence $B\subseteq Y$ and $\Lambda B\subseteq Y$.
Conversely, let $y\in Y$. Since $\Lambda$ acts by isometries,
$x\in\cl{\Lambda y}$, so $\Lambda y$ meets the neighbourhood $B$ of $x$
and $y\in\Lambda B$. Thus the open set $\Lambda B$ is equal to
$\cl{\Lambda x}$ for every $x\in B$. So it is closed, and every
$\Lambda$-orbit in $\Lambda B$, which meets $B$, is dense in it.

(b) Let $x\in X$, $Y=\cl{\Gamma x}$ and $u=\min\{1,\rho(\,\cdot\,,Y)\}$.
Then $\mu(E)=\int_Eu\,dm$ is a $\Gamma$-invariant locally finite Borel
charge. By hypothesis $\mu=c\,m$ for some $c\ge0$, and by continuity and
full support $u=c$ on $X$. Since $u(x)=0$, we get $c=0$ and $Y=X$.
\end{proof}

The following lemma enlarges the set in \cref{def:local-gap} without
changing $S$.

\begin{lemma}[label=lem:exhaustion, name={Exhaustion}]
Suppose that the action has local spectral gap on $A$ with $S$, and that
$\langle S\rangle A=X$. Then every compact subset of $X$ is contained in
a relatively compact open set on which the action has local spectral gap
with $S$. If $X$ is compact, then the action has local spectral gap on
$X$ with $S$.
\end{lemma}

\begin{proof}
We show that local spectral gap with $S$ passes from $A$ to
$A'=A\cup SA$. Let $u\in L^2(m)$ and $c=u_A$. Since the elements of $S$
preserve $m$,
\begin{align*}
 \int_{A'}\abs{u-u_{A'}}^2\,dm\le\int_{A'}\abs{u-c}^2\,dm
 &\le\int_A\abs{u-c}^2\,dm+\sum_{s\in S}\int_A\abs{u\circ s-c}^2\,dm\\
 &\le(1+2\abs S)\int_A\abs{u-c}^2\,dm
 +2\sum_{s\in S}\int_A\abs{u-u\circ s}^2\,dm ,
\end{align*}
and \eqref{eq:rig-local-gap} on $A$ bounds the first integral in the last
line by a multiple of the sum that follows it. That sum does not decrease
when $A$ is replaced by $A'$, which proves the claim. The sets $A_0=A$ and
$A_{j+1}=A_j\cup SA_j$ are open and relatively compact, and they increase
to $\langle S\rangle A=X$. So every compact set, and $X$ itself if it is
compact, is contained in some $A_j$.
\end{proof}

\subsection{The gap for singular measures}\label{sec:rig-measures}

We pass from $L^2$ to $L^1$, and then from functions to measures by
averaging over small balls. The first step applies
\eqref{eq:rig-local-gap} to a combination of the square roots of the
positive and negative parts of $h-h_B$, balanced so that its mean on $B$
vanishes.

\begin{lemma}[label=lem:l1-gap, name={The gap in $L^1$}]
Suppose that the action has local spectral gap on $B$ with $S$ and $C$.
Then every Borel function $h\colon X\to\R$ which is $m$-integrable on
$B\cup SB$ satisfies
\begin{equation}\label{eq:rig-l1-gap}
 \int_B\abs{h-h_B}\,dm\le2C\sum_{s\in S}\int_B\abs{h-h\circ s}\,dm .
\end{equation}
\end{lemma}

\begin{proof}
Let $g=h-h_B$, with positive and negative parts $g_+$ and $g_-$. Since
$g_B=0$, the integrals of $g_+$ and $g_-$ over $B$ are both equal to
$d=\frac12\int_B\abs g\,dm$. We may assume that $d>0$. Then
$\int_B\sqrt{g_+}\,dm$ and $\int_B\sqrt{g_-}\,dm$ are positive, so there
are $\alpha,\beta>0$ with $\alpha^2+\beta^2=1$ for which the function
\[
 u=\ind_{B\cup SB}\bigl(\alpha\sqrt{g_+}-\beta\sqrt{g_-}\bigr)
\]
satisfies $u_B=0$. We have $u^2\le\abs g\ind_{B\cup SB}$, so $u\in L^2(m)$,
and $\int_Bu^2\,dm=(\alpha^2+\beta^2)d=d$. For real numbers $a$ and $b$,
the Cauchy--Schwarz inequality and
$(\sqrt p-\sqrt q)^2\le\abs{p-q}$ for $p,q\ge0$ give
\[
 \bigl(\alpha(\sqrt{a_+}-\sqrt{b_+})-\beta(\sqrt{a_-}-\sqrt{b_-})\bigr)^2
 \le\abs{a_+-b_+}+\abs{a_--b_-}=\abs{a-b}.
\]
With $a=g(x)$ and $b=g(sx)$ for $x\in B$ this reads
$\abs{u-u\circ s}^2\le\abs{h-h\circ s}$ on $B$, and \eqref{eq:rig-local-gap}
for $u$ gives $d\le C\sum_{s\in S}\int_B\abs{h-h\circ s}\,dm$.
\end{proof}

\begin{proposition}[label=prop:measure-gap, name={The gap for singular measures}]
Suppose that the action is minimal and has local spectral gap on $B$ with
$S$ and $C$. Then every finite Borel measure $\nu$ on $X$ which is
singular to $m$ satisfies
\begin{equation}\label{eq:rig-singular-gap}
 \nu(B)\le C\sum_{s\in S}\abs{s_*\nu-\nu}(\cl B).
\end{equation}
\end{proposition}

\begin{proof}
For $y\in X$ and $r>0$ let $D(y,r)=\{x\in X:\rho(x,y)<r\}$. We first show
that $m(D(y,r))$ does not depend on $y$. If $y_n\to y$, then every point
of $D(y,r)$ belongs to $D(y_n,r)$ for all large $n$, so by Fatou's lemma
the function $y\mapsto m(D(y,r))$ is lower semicontinuous. It is also
$\Gamma$-invariant. Hence for every $t$ the set $\{y:m(D(y,r))\le t\}$ is
closed and invariant, and by minimality it is empty or equal to $X$. So
the function is a constant $v_r$. We have $v_r>0$, and $v_r<\infty$ for all
small $r$, because some point of $X$ has a relatively compact
neighbourhood. We consider only such $r$, and put
\[
 h_r(x)=\frac{\nu(D(x,r))}{v_r}\qquad(x\in X).
\]
This function is bounded, and it is Borel because it is lower
semicontinuous by the same argument. By Tonelli's theorem, which applies
since $X$ is separable and $m$ is $\sigma$-finite,
\begin{equation}\label{eq:rig-average}
 \int_Eh_r\,dm=\int_X\frac{m(E\cap D(y,r))}{v_r}\,d\nu(y)
 \qquad\text{for every }E\in\Bor(X).
\end{equation}

\emph{Upper bound.} Let $s\in S$. Since $s$ is an isometry,
$\nu(D(s^{-1}x,r))=s_*\nu(D(x,r))$, and therefore
$v_r\abs{h_r-h_r\circ s^{-1}}(x)\le\abs{\nu-s_*\nu}(D(x,r))$. Let $B^r$ be
the set of points at distance less than $r$ from $B$. By
\eqref{eq:rig-average} for the measure $\abs{\nu-s_*\nu}$ in place of
$\nu$,
\[
 \int_B\abs{h_r-h_r\circ s^{-1}}\,dm\le\abs{\nu-s_*\nu}(B^r).
\]

\emph{Lower bound.} Let $\tau>0$. Since $\nu$ is supported on an $m$-null
Borel set, by regularity there is a closed $m$-null set $Q\subseteq B$ with
$\nu(Q)\ge\nu(B)-\tau$. It is compact because it is contained in
$\cl B$, and since $m(B)<\infty$ it has an open neighbourhood
$O\subseteq B$ with $m(O)\le\tau$. For all small $r$ we have
$D(y,r)\subseteq O$ for every $y\in Q$, and then
$\int_Oh_r\,dm\ge\nu(Q)$ by \eqref{eq:rig-average}. The mean of $h_r$ on $B$
is at most $\nu(X)/m(B)$, again by \eqref{eq:rig-average}. Since
$h_r-(h_r)_B$ has mean zero on $B$,
\[
 \int_B\abs{h_r-(h_r)_B}\,dm\ge2\int_O\bigl(h_r-(h_r)_B\bigr)\,dm
 \ge2\bigl(\nu(B)-\tau\bigr)-\frac{2\tau\,\nu(X)}{m(B)} .
\]

By \cref{lem:l1-gap} the left side is at most
$2C\sum_{s\in S}\abs{\nu-s_*\nu}(B^r)$. The sets $B^r$ decrease to $\cl B$
as $r\to0$, and the measures $\abs{\nu-s_*\nu}$ are finite. Letting first
$r\to0$ and then $\tau\to0$, we obtain \eqref{eq:rig-singular-gap}.
\end{proof}

\subsection{Proof of the rigidity theorem}\label{sec:rig-proof}

The next lemma is dual to \cref{lem:l1-gap}. It shows that, up to a null
set, every bounded Borel function on $B$ of integral zero is the
divergence of a bounded field.

\begin{lemma}[label=lem:divergence-solution, name={Bounded solutions of the divergence equation}]
Suppose that the action is minimal and has local spectral gap on $B$ with
$S$ and $C$. Let $f\in\Bb(X)$ vanish outside $B$ and satisfy
$\int_Bf\,dm=0$. Then there is a field $H=(H_s)_{s\in S}$ with $H_s=0$
outside $B$ and $\abs{H_s}\le2C\norm f_\infty$ for every $s\in S$ such
that $\Div_SH=f$ $m$-almost everywhere.
\end{lemma}

\begin{proof}
Consider the linear map $G\colon L^1(m)\to L^1(m)^S$ given by
$Gh=\bigl(\ind_B(h-h\circ s)\bigr)_{s\in S}$, where $L^1(m)^S$ carries the
sum of the norms. For $h\in L^1(m)$, \cref{lem:l1-gap} gives
\[
 \Bigl\lvert\int_Xfh\,dm\Bigr\rvert
 =\Bigl\lvert\int_Bf\,(h-h_B)\,dm\Bigr\rvert
 \le2C\norm f_\infty\norm{Gh}.
\]
So $Gh\mapsto\int fh\,dm$ is a well-defined functional on the range of
$G$ of norm at most $2C\norm f_\infty$. We extend it to $L^1(m)^S$ by the
Hahn--Banach theorem. Since $m$ is $\sigma$-finite, the extension is
represented by Borel functions $\theta_s$, which we choose such that
$\abs{\theta_s}\le2C\norm f_\infty$ everywhere. Put $H_s=\ind_B\theta_s$. Then, for
every $h\in L^1(m)$,
\[
 \int_Xfh\,dm=\sum_{s\in S}\int_XH_s\,(h-h\circ s)\,dm
 =\int_Xh\,\Div_SH\,dm ,
\]
because $s$ preserves $m$. Hence $\Div_SH=f$ almost everywhere.
\end{proof}

\begin{proof}[Proof of \cref{thm:rigidity}, \ref{it:rig-some} implies \ref{it:rig-rigid}]
Suppose that the action has local spectral gap on $B$ with $S$ and $C$,
and let $\mu$ be a $\Gamma$-invariant locally finite Borel charge. By
minimality $\Gamma B=X$. By \cref{prop:measure-gap}, condition~(2) of
\cref{thm:null-local} holds with $U=B$, $K=\cl B$ and $\delta=1/C$. So
$\mu$ vanishes on relatively compact $m$-null Borel sets.

Let $E\subseteq B$ be a Borel set, and let $H$ be the field given by
\cref{lem:divergence-solution} for
$f=\ind_E-\frac{m(E)}{m(B)}\ind_B$. The functions $f$ and $\Div_SH$ vanish
outside $B\cup SB$, so $\{f\ne\Div_SH\}$ is a relatively compact null set,
and $\mu(f)=\mu(\Div_SH)=0$ by \eqref{eq:integral-bound} and
\cref{lem:div-zero}. Hence $\mu(E)=c\,m(E)$ with $c=\mu(B)/m(B)$.

A relatively compact Borel set is covered by finitely many translates
$gB$, so it is a finite disjoint union of Borel sets of the form $gE$ with
$g\in\Gamma$ and $E\subseteq B$. By invariance $\mu=c\,m$ on all
relatively compact Borel sets.
\end{proof}

\begin{proof}[Proof of \cref{thm:rigidity}, \ref{it:rig-rigid} implies \ref{it:rig-every} implies \ref{it:rig-some}]
The second implication holds because $X$ has nonempty relatively compact
open subsets. Assume~\ref{it:rig-rigid}, and let $B$ be a nonempty
relatively compact open set. For a measurable set $B$ with
$0<m(B)<\infty$ and an ergodic measure-preserving action of a countable
group on a standard measure space, \cite[Theorem~7.6]{BISG} states that
the following are equivalent: the action has local spectral gap with
respect to $B$, and every $\Gamma$-invariant positive linear functional
$\theta$ on $L^\infty_B(X,m)$ is a multiple of integration against $m$.
Here $L^\infty_B(X,m)$ is the space of those complex-valued
$f\in L^\infty(X,m)$ that
vanish almost everywhere outside a finite union of translates of
$B$~\cite[Notation~7.4]{BISG}. We verify these hypotheses and the
uniqueness of $\theta$.

The space $X$ is locally compact, metrizable and separable, hence Polish,
and $m$ is $\sigma$-finite. The action is ergodic: if $E'$ is a Borel set
with $m(gE'\mathbin\triangle E')=0$ for every $g\in\Gamma$, then
$E\mapsto m(E\cap E')$ is a $\Gamma$-invariant locally finite Borel
charge, so it equals $c\,m$ for some $c\ge0$. Taking $E\subseteq E'$ and
$E\subseteq X\setminus E'$, we see that $E'$ is null if $c\ne1$ and that
$X\setminus E'$ is null if $c=1$.

Let $\theta$ be a $\Gamma$-invariant positive linear functional on
$L^\infty_B(X,m)$. By minimality every relatively compact Borel set $E$ is
contained in a finite union of translates of $B$, so $\mu(E)=\theta(\ind_E)$
defines a $\Gamma$-invariant locally finite Borel charge.
By~\ref{it:rig-rigid} there is $\alpha\ge0$ with $\theta(\ind_E)=\alpha\,m(E)$
for all such $E$. A real-valued element of $L^\infty_B(X,m)$ is represented by
a bounded Borel function $f$ which vanishes outside a finite union $R$ of
translates of $B$. Then $f$ is a uniform limit of simple Borel functions
vanishing outside $R$, and $\abs{\theta(w)}\le\norm w_\infty\theta(\ind_R)$
for real-valued $w$ vanishing outside $R$. Hence $\theta(f)=\alpha\int f\,dm$,
and the same holds for complex-valued $f$ by linearity.
\end{proof}

\subsection{Compact spaces}\label{sec:rig-compact}

For compact $X$ the theorem concerns a fixed finite set of isometries.
The corresponding equivalence for invariant means on $L^\infty(X,m)$ is
due to Rosenblatt~\cite{Rosenblatt1981} and
Schmidt~\cite{Schmidt1981}, with a correction by Furman and
Shalom~\cite[Section~5]{FurmanShalom}, see~\cite[Theorem~7.3]{BISG}.

\begin{corollary}[label=cor:compact, name={Compact spaces}]
Let $X$ be a nonempty compact metric space, let $m$ be a Borel
probability measure on $X$ of full support, and let $S$ be a finite
nonempty symmetric set of $m$-preserving isometries of $X$. Then $m$ is
the only $S$-invariant probability charge on $\Bor(X)$ if and only if
$(X,S,m)$ has a spectral gap.
\end{corollary}

\begin{proof}
Let $\Gamma$ be the countable group of isometries generated by $S$. A
charge is $S$-invariant if and only if it is $\Gamma$-invariant, and the
nonzero locally finite Borel charges on $X$ are the positive multiples of
the probability charges on $\Bor(X)$. So $m$ is the only $S$-invariant
probability charge if and only if condition~\ref{it:rig-rigid} of
\cref{thm:rigidity} holds for $\Gamma$.

If $(X,S,m)$ has a spectral gap, then the action of $\Gamma$ has local
spectral gap on $X$ with $S$. It is minimal by \cref{prop:minimal}(a),
and \ref{it:rig-rigid} follows from \cref{thm:rigidity}. Conversely,
if~\ref{it:rig-rigid} holds, then the action is minimal by
\cref{prop:minimal}(b), and by \cref{thm:rigidity} it has local spectral
gap on $X$ with some finite symmetric set $S_0\subseteq\Gamma$. If
$g\in S_0$ is a product of $k$ elements of $S$, then
$\norm{u-u\circ g}_{L^2(m)}\le k\max_{s\in S}\norm{u-u\circ s}_{L^2(m)}$
by the triangle inequality and the invariance of $m$. Hence $(X,S,m)$ has
a spectral gap.
\end{proof}

\section{Two centres}\label{sec:centres}

The main result of this section, \cref{thm:two-centres}, prescribes the
finite set for which local spectral gap holds. We take finite sets $S_p$
and $S_q$ of isometries of a Riemannian manifold which fix two points $p$
and $q$, and assume only that each of them has a spectral gap on the unit
tangent sphere at its fixed point. Unless $q$ is the only point at its
distance from $p$, the set $S_p\cup S_q$ then has local spectral gap on
arbitrarily large sets, and the Riemannian volume is, up to scaling, the
only invariant locally finite Borel charge.

Let $X$ be a complete connected Riemannian manifold without boundary, with
distance $\rho$ and Riemannian volume $m$. By an isometry of $X$ we mean a
Riemannian isometry, or equivalently a distance-preserving map of $X$ onto
itself~\cite{MyersSteenrod}. For $z\in X$ let $U_zX$ be the unit sphere of
the tangent space $T_zX$, with the angular metric and the normalized surface
measure $\sigma_z$. An isometry $s$ fixing $z$ has a derivative
$d_zs\colon U_zX\to U_zX$, which is an isometry preserving $\sigma_z$. A
finite nonempty symmetric set $S_z$ of isometries fixing $z$ has a
\emph{tangent gap} at $z$ if the system
$(U_zX,\{d_zs:s\in S_z\},\sigma_z)$ has a spectral gap in the sense of
\cref{def:spectral-gap}.

\begin{theorem}[label=thm:two-centres, store=thm-two-centres, name={Two centres}]
Let $X$ be a complete connected Riemannian manifold without boundary, of
dimension at least three, with distance $\rho$ and Riemannian volume $m$.
Let $p,q\in X$ be distinct, and let $S_p$ and $S_q$ be finite nonempty
symmetric sets of isometries of $X$ fixing $p$ and $q$, respectively, whose
derivatives have spectral gaps on the unit tangent spheres $U_pX$ and
$U_qX$ with their normalized surface measures. Put $S=S_p\cup S_q$ and $\Gamma=\langle S\rangle$. The following are
equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:ctr-point} Some point other than $q$ lies at distance
$\rho(p,q)$ from $p$.
\item\label{it:ctr-gap} The action of $\Gamma$ on $X$ has local spectral gap
with $S$ on some nonempty relatively compact open set.
\item\label{it:ctr-minimal} The action of $\Gamma$ on $X$ is minimal.
\item\label{it:ctr-charges} Every $S$-invariant locally finite Borel charge
on $X$ is a scalar multiple of $m$.
\end{enumerate}
Condition~\ref{it:ctr-point} holds whenever $X$ is noncompact. Under these
conditions every compact subset of $X$ lies in a relatively compact open set
on which the action has local spectral gap with $S$, and if $X$ is compact,
then $(X,S,m/m(X))$ has a spectral gap.
\end{theorem}

Condition~\ref{it:ctr-point} says that some element of $S_p$ moves $q$, as we
show after \cref{lem:polar}. Since~\ref{it:ctr-minimal} is symmetric in $p$
and $q$, so is~\ref{it:ctr-point}. In dimension two the hypotheses are never
satisfied, because by Dirichlet's theorem on simultaneous approximation no
finite set of isometries of a circle has a spectral gap. The manifolds on
which the hypotheses can be met together with~\ref{it:ctr-point} are
determined in \cref{thm:two-point}.

\begin{remark}[label=rem:antipodal, name={Antipodal points}]
On the round sphere $\Sph^d$, $d\ge3$, condition~\ref{it:ctr-point} says that
$q\ne-p$. For $q=-p$ the hypotheses of \cref{thm:two-centres} can hold while
its conditions fail. An isometry fixing $p$ also fixes $-p$ and has the same
derivative at both points, as a linear map of $p^\perp$. So a set with a
tangent gap at $p$, which exists by \cref{lem:isotropy}, also has a tangent
gap at $-p$, and we may take $S_p=S_q$. The group $\Gamma$ then fixes $p$.
\end{remark}

The proof rests on the following observation. The set $S_p$ controls a
function up to its averages over the spheres about $p$, that is, up to a
function of the distance $r$ to $p$, and $S_q$ controls it up to a function
of the distance $t$ to $q$. A function which is close both to a function of
$r$ and to a function of $t$ is close to a constant, provided that $r$ and
$t$ are sufficiently independent. This is needed only on one pair of thin
annuli (\cref{fig:two-centres}), and one point at which the differentials of
$r$ and $t$ are independent provides it. The passage from the two annuli to
all of $X$ is a consequence of \cref{sec:rigidity}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,font=\small,
 pt/.style={circle,fill,inner sep=1.2pt}]
 \coordinate (p) at (0,0);
 \coordinate (q) at (2.4,0);
 \coordinate (x) at (1.375,1.717);
 \fill[blue!12,even odd rule] (p) circle (2.5) (p) circle (1.9);
 \fill[red!12,even odd rule] (q) circle (2.3) (q) circle (1.7);
 \begin{scope}[even odd rule]
  \clip (-3,-3) rectangle (5.2,3);
  \clip (p) circle (2.5);
  \clip (q) circle (2.3);
  \clip (p) circle (1.9) (p) circle (7);
  \clip (q) circle (1.7) (q) circle (7);
  \fill[black!45] (-3,-3) rectangle (5.2,3);
 \end{scope}
 \draw (p) circle (2.5); \draw (p) circle (1.9);
 \draw (q) circle (2.3); \draw (q) circle (1.7);
 \draw[densely dashed] (p) -- node[left=1pt,pos=0.74] {$r$} (x);
 \draw[densely dashed] (q) -- node[right=1pt,pos=0.55] {$t$} (x);
 \node[pt,label=left:$p$] at (p) {};
 \node[pt,label=right:$q$] at (q) {};
 \node[pt] at (x) {};
 \node[left] at (-2.5,0) {$D_p$};
 \node[right] at (4.7,0) {$D_q$};
 \draw[<-,shorten <=1pt] (1.42,2.0) -- (1.9,2.85) node[above] {$D_p\cap D_q$};
\end{tikzpicture}
\caption{Thin annuli about the two centres, in a plane section.}
\label{fig:two-centres}
\end{figure}

\subsection{Gluing two radial gaps}\label{sec:ctr-gluing}

The following proposition makes the observation precise. For a finite Borel
measure $\alpha$ on $X$ and a Borel map $\pi$ we write $\pi_*\alpha$ for the
push-forward, and $m|_D$ for the restriction of $m$ to $D$.

\begin{proposition}[label=prop:gluing, name={Gluing two radial gaps}]
Let $X$ be a locally compact metric space, let $m$ be a Radon measure on $X$
of full support, and let a countable group $\Gamma$ act on $X$ by
$m$-preserving isometries. Let $r,t\colon X\to[0,\infty)$ be continuous, let
$D_p,D_q\subseteq X$ be nonempty relatively compact open sets, and let
$S_p,S_q\subseteq\Gamma$ be finite, nonempty and symmetric. Suppose that
there are constants $C_1,\theta>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:glue-radial} For every $h\in L^2(m)$ there are Borel functions
$f,g\colon[0,\infty)\to\R$ such that
\[
 \int_{D_p}\abs{h-f\circ r}^2\,dm
 \le C_1\sum_{s\in S_p}\int_{D_p}\abs{h-h\circ s}^2\,dm,
 \quad
 \int_{D_q}\abs{h-g\circ t}^2\,dm
 \le C_1\sum_{s\in S_q}\int_{D_q}\abs{h-h\circ s}^2\,dm .
\]
\item\label{it:glue-product} The joint distribution of $r$ and $t$ on
$D_p\cap D_q$ dominates a multiple of the product of the two radial
distributions:
\[
 (r,t)_*(m|_{D_p\cap D_q})\ge\theta\;r_*(m|_{D_p})\otimes t_*(m|_{D_q}).
\]
\end{enumerate}
Then the action of $\Gamma$ has local spectral gap on $D_p\cup D_q$ with
$S_p\cup S_q$, and with a constant depending only on $C_1$, $\theta$,
$m(D_p)$ and $m(D_q)$.
\end{proposition}

\begin{proof}
Put $Z=D_p\cap D_q$, $B=D_p\cup D_q$ and $S=S_p\cup S_q$. Let $h\in L^2(m)$,
choose $f$ and $g$ as in~\ref{it:glue-radial}, and put
\[
 F=f\circ r,\qquad G=g\circ t,\qquad
 \delta^2=\int_{D_p}\abs{h-F}^2\,dm+\int_{D_q}\abs{h-G}^2\,dm .
\]
Then $F\in L^2(D_p,m)$ and $G\in L^2(D_q,m)$. Let $c$ be the mean of $G$
on~$D_q$. We first show that both $F$ and $G$ are close to $c$. For every
$x\in D_p$,
\[
 \int_{D_q}\abs{F(x)-G(y)}^2\,dm(y)
 =m(D_q)\,\abs{F(x)-c}^2+\int_{D_q}\abs{G-c}^2\,dm .
\]
We integrate over $x\in D_p$ and apply~\ref{it:glue-product} to the function
$(\ell,\ell')\mapsto\abs{f(\ell)-g(\ell')}^2$. With
$\lambda=\theta\min\{m(D_p),m(D_q)\}$ this gives
\begin{align*}
 \int_Z\abs{F-G}^2\,dm
 &\ge\theta\int_{D_p}\int_{D_q}\abs{F(x)-G(y)}^2\,dm(y)\,dm(x)\\
 &\ge\lambda\Bigl(\int_{D_p}\abs{F-c}^2\,dm+\int_{D_q}\abs{G-c}^2\,dm\Bigr).
\end{align*}
On $Z$ both $F$ and $G$ are close to $h$, so the left side is at most
$2\delta^2$. Writing $h-c$ as $(h-F)+(F-c)$ on $D_p$ and as $(h-G)+(G-c)$ on
$D_q$, we obtain
\[
 \int_B\abs{h-c}^2\,dm
 \le2\delta^2+2\int_{D_p}\abs{F-c}^2\,dm+2\int_{D_q}\abs{G-c}^2\,dm
 \le\Bigl(2+\frac4\lambda\Bigr)\delta^2 .
\]
The left side is at least $\int_B\abs{h-h_B}^2\,dm$, and
by~\ref{it:glue-radial}
\[
 \delta^2\le2C_1\sum_{s\in S}\int_B\abs{h-h\circ s}^2\,dm,
\]
the factor $2$ accounting for the elements of $S_p\cap S_q$.
\end{proof}

\subsection{Polar coordinates}\label{sec:ctr-polar}

To verify condition~\ref{it:glue-radial} of \cref{prop:gluing} on a manifold we
show that a tangent gap forces
the geodesics from the centre to stay minimizing for the same length of time
in all directions. Hence there are global polar coordinates, and on each
distance sphere we can apply the tangent gap.

For the rest of the section $X$ is a complete connected Riemannian manifold
without boundary, of dimension $d\ge2$. By the Hopf--Rinow
theorem~\cite[Theorems~3.3.2 and~3.3.5]{Gorodski}, bounded sets are
relatively compact and any two points are joined by a minimizing geodesic.
For $z\in X$ put
\[
 r_z=\rho(z,\,\cdot\,),\qquad
 L_z=\sup_{x\in X}r_z(x)\in(0,\infty],\qquad
 \Theta_z(\ell,\xi)=\exp_z(\ell\xi)\quad(\ell\ge0,\ \xi\in U_zX).
\]
An isometry $s$ fixing $z$ preserves $r_z$ and maps geodesics to geodesics,
so
\begin{equation}\label{eq:ctr-equivariance}
 s(\Theta_z(\ell,\xi))=\Theta_z(\ell,d_zs\,\xi)\qquad(\ell\ge0,\ \xi\in U_zX).
\end{equation}
If $S_z$ has a tangent gap at $z$, then \cref{prop:minimal}(a), applied to
the compact space $U_zX$ in the role of $B$ and $X$, shows that the group
generated by the derivatives $d_zs$, $s\in S_z$, acts minimally on $U_zX$.

\begin{lemma}[label=lem:polar, name={Polar coordinates}]
Let $z\in X$, and let $S_z$ be a finite nonempty symmetric set of isometries
fixing $z$ with a tangent gap at $z$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:polar-diffeo} The map $\Theta_z$ is a diffeomorphism of
$(0,L_z)\times U_zX$ onto the open set $\{0<r_z<L_z\}$, and
$r_z(\Theta_z(\ell,\xi))=\ell$ for $0<\ell<L_z$ and $\xi\in U_zX$. In
particular, $r_z$ is smooth on $\{0<r_z<L_z\}$ with nonvanishing
differential.
\item\label{it:polar-density} There is a continuous function
$w_z\colon(0,L_z)\to(0,\infty)$ such that
\[
 \int_{\{0<r_z<L_z\}}\varphi\,dm
 =\int_0^{L_z}w_z(\ell)\int_{U_zX}\varphi(\Theta_z(\ell,\xi))\,d\sigma_z(\xi)\,d\ell
\]
for every Borel function $\varphi\colon X\to[0,\infty]$.
\item\label{it:polar-gap} There is a constant $C_z>0$ such that, for every
open interval $I\subseteq(0,L_z)$ and every $h\in L^2(m)$, some Borel
function $f\colon[0,\infty)\to\R$ satisfies
\[
 \int_{\{r_z\in I\}}\abs{h-f\circ r_z}^2\,dm
 \le C_z\sum_{s\in S_z}\int_{\{r_z\in I\}}\abs{h-h\circ s}^2\,dm .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:polar-diffeo} Let $0<\ell<L_z$, and let $Y_\ell$ be the set of
$\xi\in U_zX$ with $r_z(\Theta_z(\ell,\xi))=\ell$, that is, of the directions
in which the geodesic from $z$ is minimizing up to time $\ell$. This set is
closed, it is invariant under the derivatives of the elements of $S_z$
by~\eqref{eq:ctr-equivariance}, and it is nonempty, since it contains the
initial velocity of a minimizing geodesic from $z$ to any point $x$ with
$r_z(x)>\ell$. By minimality $Y_\ell=U_zX$. Thus every unit-speed geodesic
from $z$ is minimizing exactly up to time $L_z$, so the cut locus of $z$ is
empty if $L_z=\infty$ and equals $\{r_z=L_z\}$ otherwise. Since $\exp_z$ is a
diffeomorphism from the star-shaped domain bounded by the cut times onto the
complement of the cut locus
\cite[Proposition~3.4.3 and Corollary~5.5.4]{Gorodski}, the assertion
follows.

\ref{it:polar-density} By~\ref{it:polar-diffeo} the formula holds with a
continuous positive density $j(\ell,\xi)$ in place of $w_z(\ell)$. Each
$s\in S_z$ preserves $m$ and acts in the coordinates $(\ell,\xi)$ by $d_zs$ on
the second coordinate, so $j(\ell,d_zs\,\xi)=j(\ell,\xi)$. By minimality
$j(\ell,\,\cdot\,)$ is constant.

\ref{it:polar-gap} By \cref{def:spectral-gap} there is $C_z>0$ with
$\norm{v-\sigma_z(v)}^2\le C_z\sum_{s\in S_z}\norm{v\circ d_zs-v}^2$ for all
$v\in L^2(\sigma_z)$, where $\sigma_z(v)$ is the mean of $v$. For
$\ell\in I$ put $h_\ell(\xi)=h(\Theta_z(\ell,\xi))$, where $h$ is represented
by a Borel function. By Fubini's theorem $\norm{h_\ell}^2$ is a Borel function
of $\ell\in I$ with values in $[0,\infty]$, and by~\ref{it:polar-density} it is
finite for almost every $\ell$. Let $f(\ell)=\sigma_z(h_\ell)$ if it is finite,
and $f(\ell)=0$ for all other $\ell\ge0$. Then $f$ is a Borel function. Since
$h_\ell\circ d_zs=(h\circ s)_\ell$ by~\eqref{eq:ctr-equivariance}, the
assertion follows by applying the inequality to $v=h_\ell$, multiplying by
$w_z(\ell)$ and integrating over $I$.
\end{proof}

The derivatives also describe the whole sphere $\{r_p=a\}$, where
$a=\rho(p,q)$. Every point of this sphere is $\Theta_p(a,\xi)$ for some
$\xi\in U_pX$. If every element of $S_p$ fixes $q=\Theta_p(a,\xi_0)$, then
by~\eqref{eq:ctr-equivariance} the continuous map $\Theta_p(a,\,\cdot\,)$
takes the value $q$ on the orbit of $\xi_0$, which is dense, and so
$\{r_p=a\}=\{q\}$. Conversely, if $\{r_p=a\}=\{q\}$, then every isometry
fixing $p$ fixes $q$. This is the reformulation of
\cref{thm:two-centres}\ref{it:ctr-point} announced above.

\subsection{One transverse point}\label{sec:ctr-transverse}

For the rest of the section let $p$, $q$, $S_p$, $S_q$, $S$ and $\Gamma$ be as
in \cref{thm:two-centres}, and put $a=\rho(p,q)$, $r=r_p$ and $t=r_q$. We
call $x\in X$ \emph{transverse} if $0<r(x)<L_p$, $0<t(x)<L_q$ and the
differentials of $r$ and $t$ at $x$ are linearly independent. Near such a
point $r$ and $t$ are two of the coordinates of a chart, and this gives the
product bound~\ref{it:glue-product} of \cref{prop:gluing}. A transverse point
is found halfway between $p$ and the sphere $\{r=a\}$.

\begin{lemma}[label=lem:transverse, name={Transverse points}]
Let $p$, $q$, $S_p$, $S_q$, $S$ and $\Gamma$ be as in \cref{thm:two-centres},
and let $a=\rho(p,q)$, $r=r_p$ and $t=r_q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:trans-exists} If some point other than $q$ lies at distance
$a$ from $p$, then there is a transverse point $x$ with $r(x)=a/2$.
\item\label{it:trans-gap} If $x$ is a transverse point, then there are open
intervals $I\ni r(x)$ and $J\ni t(x)$ such that the action of $\Gamma$ has
local spectral gap with $S$ on $\{r\in I\}\cup\{t\in J\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:trans-exists} Let $q'\ne q$ with $r(q')=a$, let $\xi_0,\xi_1\in U_pX$
be the initial velocities of minimizing geodesics from $p$ to $q$ and to
$q'$, and put $x_i=\Theta_p(a/2,\xi_i)$. Since $a/2<a\le L_p$, the function
$r$ equals $a/2$ on $\Theta_p(\{a/2\}\times U_pX)$, and so $t\ge a/2$ there by
the triangle inequality.

At the midpoint $x_0$ we have $t(x_0)=a/2$. We claim that $t(x_1)>a/2$.
Otherwise the geodesic from $p$ to $x_1$ with initial velocity $\xi_1$,
followed by a unit-speed minimizing geodesic from $x_1$ to $q$, has length
$a=\rho(p,q)$. It is therefore minimizing, hence a smooth
geodesic~\cite[Lemma~3.2.5 and Theorem~3.2.6]{Gorodski}, and coincides with
$\ell\mapsto\Theta_p(\ell,\xi_1)$. At time $a$ this gives $q=q'$, a
contradiction.

The sphere $U_pX$ is connected, so there is a smooth path $\gamma$ in it from
$\xi_0$ to $\xi_1$. The function
$\varphi(\tau)=t(\Theta_p(a/2,\gamma(\tau)))$ goes from $a/2$ to $t(x_1)$.
Whenever $a/2<\varphi(\tau)<t(x_1)$ we have $0<\varphi(\tau)<L_q$, so $\varphi$
is smooth near $\tau$ by \cref{lem:polar}\ref{it:polar-diffeo} at $q$. If
$\varphi'$ vanished at all these $\tau$, then $\varphi$ would be locally
constant where its values lie strictly between $a/2$ and $t(x_1)$, and, being
continuous, could not pass from one to the other. So there is $\tau$ with
$a/2<\varphi(\tau)<t(x_1)$ and $\varphi'(\tau)\ne0$. Put
$x=\Theta_p(a/2,\gamma(\tau))$. The velocity at $x$ of the path
$\Theta_p(a/2,\gamma(\,\cdot\,))$ is annihilated by the differential of $r$,
which is nonzero, but not by the differential of $t$. Hence $x$ is
transverse.

\ref{it:trans-gap} By the inverse function theorem $r$ and $t$ can be
completed to a chart $\phi=(r,t,z_1,\ldots,z_{d-2})$ on a neighbourhood of
$x$ contained in $\{0<r<L_p,\ 0<t<L_q\}$. Its image contains a box
$\cl I\times\cl J\times\cl Q$ around $\phi(x)$, where $I$ and $J$ are bounded
open intervals and $Q\subseteq\R^{d-2}$ is a bounded open box. In particular
$\cl I\subseteq(0,L_p)$ and $\cl J\subseteq(0,L_q)$. Put
\[
 D_p=\{r\in I\},\qquad D_q=\{t\in J\}.
\]
These are open sets containing $x$, and they are relatively compact because
they are bounded. By \cref{lem:polar}\ref{it:polar-gap}, applied at $p$ and
at $q$, they satisfy condition~\ref{it:glue-radial} of \cref{prop:gluing}.

For condition~\ref{it:glue-product}, let $\omega_0>0$ be the minimum on
$\cl I\times\cl J\times\cl Q$ of the density of $m$ in the chart $\phi$, and let
$W$ be an upper bound for $w_p$ on $\cl I$ and for $w_q$ on $\cl J$. For every
Borel function $\psi\colon[0,\infty)^2\to[0,\infty]$, the chart and
\cref{lem:polar}\ref{it:polar-density} give
\[
 \int_{D_p\cap D_q}\psi(r,t)\,dm
 \ge\omega_0\abs Q\int_I\int_J\psi(\ell,\ell')\,d\ell'\,d\ell
 \ge\frac{\omega_0\abs Q}{W^2}
 \int_{D_p}\int_{D_q}\psi(r(x'),t(y'))\,dm(y')\,dm(x'),
\]
where $\abs Q$ is the volume of $Q$. So \ref{it:glue-product} holds with
$\theta=\omega_0\abs Q/W^2$, and \cref{prop:gluing} applies.
\end{proof}

The theorem now follows from the results of \cref{sec:rigidity}.

\begin{proof}[Proof of \cref{thm:two-centres}]
If~\ref{it:ctr-point} holds, then \cref{lem:transverse} provides a nonempty
relatively compact open set $A$ on which the action has local spectral gap
with $S$, which is~\ref{it:ctr-gap}. Assume~\ref{it:ctr-gap}, and let $A$ be
such a set. Since $X$ is connected, \cref{prop:minimal}(a) shows that
$\Gamma A=X$ and that $\Gamma$ acts minimally on $X$, which
is~\ref{it:ctr-minimal}. An $S$-invariant charge is $\Gamma$-invariant, so
\cref{thm:rigidity} now gives~\ref{it:ctr-charges}. Since $\Gamma A=X$,
\cref{lem:exhaustion} gives the assertion on compact subsets of $X$, and, if
$X$ is compact, local spectral gap on $X$ with $S$, which is the spectral gap
of $(X,S,m/m(X))$.

By \cref{prop:minimal}(b), \ref{it:ctr-charges}
implies~\ref{it:ctr-minimal}. Suppose that~\ref{it:ctr-point} fails. Every
element of $S_p$ fixes $p$ and preserves the distance to $p$, so it
fixes $q$. Then $\Gamma$ fixes $q$, and~\ref{it:ctr-minimal} fails.

Finally, let $X$ be noncompact. Then $L_p=\infty$, and by
\cref{lem:polar}\ref{it:polar-diffeo} the sphere $\{r=a\}$ is the image of
$U_pX$ under an injective map. So it has more than one point.
\end{proof}

\section{Compact groups and two-point homogeneous spaces}\label{sec:groups}

This section determines where the sets $S_p$ and $S_q$ of
\cref{thm:two-centres} exist. By \cref{thm:compact-criterion}, a transitive
action of a compact connected Lie group $K$ has a spectral gap for some
finite subset of $K$ if and only if the commutator subgroup $[K,K]$ is
transitive. In dimension at least three it follows that a set with a
tangent gap at $p$ exists exactly when the isometries fixing $p$ act
transitively on $U_pX$ (\cref{lem:isotropy}), and that the hypotheses and
the equivalent conditions of \cref{thm:two-centres} can be met together
exactly on the two-point homogeneous manifolds (\cref{thm:two-point}).

If a group $K$ acts on a space $Z$ and $S\subseteq K$ is a finite nonempty
symmetric set, then $(Z,S,\sigma)$ refers to the maps $z\mapsto sz$,
$s\in S$. A compact group $L$ carries its Haar probability measure $m_L$ and
acts on itself by left translations.

\subsection{Compact groups}\label{sec:grp-compact}

The existence of a finite set with a spectral gap is a question about the
commutator subgroup because of the following fact.

\begin{proposition}[label=prop:semisimple-gap, name={Compact semisimple groups}]
Every compact connected Lie group $L$ with semisimple Lie algebra contains a
finite nonempty symmetric set $F$ such that $(L,F,m_L)$ has a spectral gap.
\end{proposition}

This is well known to experts. For $L=\SO(d)$, $d\ge3$, it goes back to
Margulis~\cite{Margulis}, Sullivan~\cite{Sullivan} and
Drinfeld~\cite{Drinfeld}, see \cite[\S1]{BI}. If the Lie algebra is simple, then
by the theorem of Benoist and de Saxc\'e~\cite[Theorem~1.2]{BdS} every finite
symmetric set which generates a dense subgroup and acts in the adjoint
representation by matrices with algebraic entries, in some basis of the Lie
algebra, has this property. We include
a derivation of the proposition from the theorem of Bourgain and Gamburd on
$\mathrm{SU}(2)$.

\begin{proof}
Let $T\subset\mathrm{SU}(2)$ consist of the matrices
\[
 \begin{pmatrix}\frac{3+4i}5&0\\[2pt]0&\frac{3-4i}5\end{pmatrix},\qquad
 \begin{pmatrix}\frac35&\frac45\\[2pt]-\frac45&\frac35\end{pmatrix}
\]
and their inverses. If $(3+4i)/5$ were a root of unity, then the sum of this
number and its inverse, which is $6/5$, would be an algebraic integer. So each
of the two matrices generates a dense subgroup of a circle subgroup. These
circles are distinct, and $\mathfrak{su}(2)$ has no two-dimensional subalgebra,
so $T$ generates a dense subgroup of $H=\mathrm{SU}(2)$. As the entries are
algebraic, $(H,T,m_H)$ has a spectral gap~\cite[Theorem~1]{BG}. Let $\kappa$ be
its constant in~\eqref{eq:rig-spectral-gap}.

This gap passes to every continuous unitary or orthogonal representation $\pi$
of $H$. Let $v$ be a vector, let $f(x)=\pi(x^{-1})v$ for $x\in H$, and let
$a=\int_Hf\,dm_H$. By invariance of $m_H$ the vector $a$ is fixed by $\pi(H)$,
so
\[
 \norm{f(x)-a}=\norm{v-a}
 \qquad\text{and}\qquad
 \norm{f(t^{-1}x)-f(x)}=\norm{\pi(t)v-v}
 \qquad(x\in H,\ t\in T).
\]
The closed real linear span of the values of $f$ is a separable real Hilbert
space. We apply the square of~\eqref{eq:rig-spectral-gap} to the coordinates
of $f$ in an orthonormal basis of this space, with the maximum replaced by the
sum over $T$, and add over the coordinates. This gives
$\kappa^2\norm{v-a}^2\le\sum_{t\in T}\norm{\pi(t)v-v}^2$, and hence
\[
 \sup_{g\in H}\norm{\pi(g)v-v}\le2\norm{v-a}
 \le2C\max_{t\in T}\norm{\pi(t)v-v},
 \qquad C=\frac{\sqrt{\abs T}}\kappa.
\]

Let $L$ be nontrivial, with Lie algebra $\mathfrak l$. The compact real form
of the complexification of $\mathfrak l$ constructed from root vectors is
spanned by copies of $\mathfrak{su}(2)$, one for each pair of opposite roots.
Since all compact real forms are conjugate, $\mathfrak l$ is spanned by
subalgebras $\mathfrak s_1,\ldots,\mathfrak s_k$ isomorphic to
$\mathfrak{su}(2)$~\cite[Theorem~6.11, (6.12) and Corollary~6.20]{Knapp}.
Since $\mathrm{SU}(2)$ is simply connected, there are continuous homomorphisms
$\pi_j\colon\mathrm{SU}(2)\to L$ whose differentials have the images
$\mathfrak s_j$. The map
$(g_1,\ldots,g_k)\mapsto\pi_1(g_1)\cdots\pi_k(g_k)$ is a submersion at the
identity, so its image contains a neighbourhood of the identity. As $L$ is
compact and connected, there is $M$ such that every element of $L$ is a product
of $M$ elements of $\bigcup_j\pi_j(\mathrm{SU}(2))$.

Put $F=\bigcup_j\pi_j(T)$. Let $h\in L^2(m_L)$, let $\norm\cdot$ be the norm of
$L^2(m_L)$, and put $\Delta=\max_{s\in F}\norm{h(s\,\cdot\,)-h}$. The estimate
for representations, applied to the left translations by
$\pi_j(\mathrm{SU}(2))$, shows that each element of $\pi_j(\mathrm{SU}(2))$
displaces $h$ by at most $2C\Delta$. Displacements are subadditive under products, so
$\norm{h(g\,\cdot\,)-h}\le2MC\Delta$ for every $g\in L$. Since
\[
 \int_L\norm{h(g\,\cdot\,)-h}^2\,dm_L(g)=2\,\norm{h-m_L(h)}^2,
\]
where $m_L(h)$ is the mean of $h$, we get
$\norm{h-m_L(h)}\le\sqrt2\,MC\Delta$. If $L$ is trivial, take $F=\{1\}$.
\end{proof}

For a compact connected Lie group $K$ we have $K=Z(K)^\circ L$, where
$Z(K)^\circ$ is the identity component of the centre and $L$ is a closed
connected subgroup with semisimple Lie
algebra~\cite[Corollary~4.25 and Theorem~4.29]{Knapp}. By the preceding proof
$L$ is generated by images of the perfect group $\mathrm{SU}(2)$. Hence
$[K,K]=[L,L]=L$, and $K/[K,K]$ is a torus. The next theorem shows that this
torus is the only obstruction to a spectral gap.

\begin{theorem}[label=thm:compact-criterion, store=thm-compact-criterion, name={Compact groups}]
Let $Z$ be a compact metric space, let $K$ be a compact connected Lie group
acting continuously and transitively on $Z$ by isometries, and let $\sigma$ be
the $K$-invariant Borel probability measure on $Z$. The following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:grp-transitive} The commutator subgroup $[K,K]$ acts
transitively on $Z$.
\item\label{it:grp-gap} There is a finite nonempty symmetric set
$S\subseteq K$ such that $(Z,S,\sigma)$ has a spectral gap.
\item\label{it:grp-charges} There is a finite nonempty symmetric set
$S\subseteq K$ such that $\sigma$ is the only $S$-invariant probability charge
on $\Bor(Z)$.
\end{enumerate}
For a given $S$ the properties in~\ref{it:grp-gap} and~\ref{it:grp-charges}
are equivalent, and if~\ref{it:grp-transitive} holds, then $S$ can be chosen in
$[K,K]$. If $Z$ is simply connected, then
\ref{it:grp-transitive}--\ref{it:grp-charges} hold.
\end{theorem}

\begin{proof}
The measure $\sigma$ has full support, because finitely many translates of a
nonempty open set cover $Z$. So for a given $S$ the equivalence of the
properties in~\ref{it:grp-gap} and~\ref{it:grp-charges} is \cref{cor:compact}.
Put $L=[K,K]$ and fix $z_0\in Z$, with stabilizer $K_{z_0}$ in $K$. The orbit
map identifies $Z$ with $K/K_{z_0}$.

Suppose that $L$ is transitive, and let $F\subseteq L$ be the finite set given
by \cref{prop:semisimple-gap}. The map $\pi\colon L\to Z$, $\pi(l)=lz_0$, sends
$m_L$ to an $L$-invariant probability measure, which is $\sigma$ by uniqueness
of the invariant measure on a homogeneous space of $L$. Hence
$u\mapsto u\circ\pi$ is an isometric embedding of $L^2(\sigma)$ into
$L^2(m_L)$ which preserves means and commutes with the action of $F$. The
spectral gap of $(L,F,m_L)$ therefore gives one for $(Z,F,\sigma)$.

Suppose now that $L$ is not transitive. We construct a map from $Z$ onto a
circle on which $K$ acts by rotations. The set $LK_{z_0}$ is a closed subgroup
of $K$. It is normal because $K/L$ is abelian, and it is proper because
$Lz_0\ne Z$. So $K/LK_{z_0}$ is a nontrivial compact connected abelian Lie
group, that is, a torus of positive dimension, and there is a continuous
surjective homomorphism $\chi$ from $K$ onto the circle
$\Sph^1\subset\mathbb C$ which is trivial on $K_{z_0}$. Hence
$\psi(kz_0)=\chi(k)$ defines a continuous surjection $\psi\colon Z\to\Sph^1$
with
\begin{equation}\label{eq:grp-character}
 \psi(kz)=\chi(k)\,\psi(z)\qquad(k\in K,\ z\in Z).
\end{equation}
The image $\psi_*\sigma$ is invariant under all rotations. So the functions
$u_n=\sqrt2\operatorname{Re}(\psi^n)$, $n\ge1$, have mean zero and norm one in
$L^2(\sigma)$, and by~\eqref{eq:grp-character}
\[
 \norm{u_n\circ s^{-1}-u_n}_{L^2(\sigma)}\le\sqrt2\,\abs{\chi(s)^n-1}
 \qquad(s\in K).
\]
Let $S\subseteq K$ be finite, nonempty and symmetric, and let $\eps>0$. By
compactness of $(\Sph^1)^S$ there are $i<j$ with
$\abs{\chi(s)^j-\chi(s)^i}<\eps$ for all $s\in S$, and then
$\abs{\chi(s)^n-1}<\eps$ for $n=j-i$. Thus $(Z,S,\sigma)$ has no spectral gap,
and~\ref{it:grp-gap} fails.

Finally, let $Z$ be simply connected, and suppose that $L$ is not transitive.
Let $\psi$ and $\chi$ be as above. The manifold $Z\cong K/K_{z_0}$ is simply
connected, so $\psi=e^{i\tilde\psi}$ for a continuous function
$\tilde\psi\colon Z\to\R$. Choose $k\in K$ with $\chi(k)=-1$. By
\eqref{eq:grp-character} the continuous function
$z\mapsto\tilde\psi(kz)-\tilde\psi(z)$ has values in $\pi+2\pi\Z$. It is
constant because $Z$ is connected, and its integral is zero because $\sigma$
is invariant under $k$. This is a contradiction.
\end{proof}

The acting group itself need not have a spectral gap. For $n\ge2$ the
commutator subgroup of the unitary group $\mathrm U(n)$ is $\mathrm{SU}(n)$,
which is transitive on the unit sphere of $\mathbb C^n$. So some finite subset
of $\mathrm{SU}(n)$ has a spectral gap on this sphere, while no finite subset
of $\mathrm U(n)$ has a spectral gap on $\mathrm U(n)$.

\subsection{Two-point homogeneous spaces}\label{sec:grp-two-point}

We return to complete connected Riemannian manifolds and use the notation
$U_pX$, $d_ps$, $\sigma_p$ and the notion of a tangent gap from
\cref{sec:centres}. The group $\Isom(X)$ of isometries of $X$, with the
compact-open topology, is a Lie group, and its point stabilizers are
compact~\cite{MyersSteenrod}, \cite[Theorem~1.2.4]{Gorodski}. In dimension at
least three the unit tangent spheres are simply connected, so
\cref{thm:compact-criterion} takes the following form for the isotropy groups.

\begin{lemma}[label=lem:isotropy, name={Tangent gaps and isotropy}]
Let $X$ be a complete connected Riemannian manifold without boundary, of
dimension at least three, let $p\in X$, and let $K_p$ be the group of
isometries of $X$ fixing $p$. There is a finite nonempty symmetric set
$S_p\subseteq K_p$ with a tangent gap at $p$ if and only if $K_p$ acts
transitively on $U_pX$ by its derivatives.
\end{lemma}

\begin{proof}
The group $K_p$ is compact and the homomorphism $k\mapsto d_pk$ is continuous,
so $H=\{d_pk:k\in K_p\}$ is a compact Lie group of isometries of $U_pX$. If
$S_p\subseteq K_p$ has a tangent gap, then the derivatives of its elements
generate a group which acts minimally on $U_pX$ by \cref{prop:minimal}(a). So
the orbits of $H$ are dense, and being compact they are equal to $U_pX$.

Conversely, let $H$ be transitive, and let $H_0$ be its identity component. The
orbits of $H_0$ are closed, there are finitely many of them, and $U_pX$ is
connected, so $H_0$ is transitive. The sphere $U_pX$ has dimension at least
two, so it is simply connected, and \cref{thm:compact-criterion} gives a finite
nonempty symmetric set $F\subseteq H_0$ such that $(U_pX,F,\sigma_p)$ has a
spectral gap. For $f\in F$ choose $k_f\in K_p$ with $d_pk_f=f$. The set
$S_p=\{k_f,k_f^{-1}:f\in F\}$ has a tangent gap at $p$, because its set of
derivatives is $F$.
\end{proof}

A connected Riemannian manifold $X$ is \emph{two-point homogeneous} if for all
$x,y,x',y'\in X$ with $\rho(x,y)=\rho(x',y')$ there is an isometry $g$ of $X$
with $gx=x'$ and $gy=y'$. These manifolds were classified by Wang~\cite{Wang}
in the compact case and by Tits~\cite{Tits} in general, see
also~\cite[p.~535]{Helgason}. In dimension at least three they are, up to a
constant rescaling of the metric, the Euclidean spaces, the spheres, the real,
complex and quaternionic projective and hyperbolic spaces, and the Cayley
projective and hyperbolic planes. The next theorem does not use the
classification.

\begin{theorem}[label=thm:two-point, store=thm-two-point, name={Two-point homogeneity}]
Let $X$ be a complete connected Riemannian manifold without boundary, of
dimension at least three. The following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:tp-sets} There are distinct points $p,q\in X$ and finite sets
$S_p$ and $S_q$ which satisfy the hypotheses and the equivalent conditions of
\cref{thm:two-centres}.
\item\label{it:tp-homogeneous} The manifold $X$ is two-point homogeneous.
\end{enumerate}
If $X$ is two-point homogeneous, then finite sets $S_p$ and $S_q$ satisfying
the hypotheses of \cref{thm:two-centres} exist for all distinct $p,q\in X$, and
the equivalent conditions hold for them unless $q$ is the only point at
distance $\rho(p,q)$ from $p$.
\end{theorem}

\begin{proof}
Assume~\ref{it:tp-sets}. By \cref{thm:two-centres} the group generated by
$S_p\cup S_q$ acts minimally, so the orbits of $\Isom(X)$ are dense. They are
also closed. Indeed, let $g_jx\to y$ for isometries $g_j$. Then $g_j^{-1}y\to
x$. Closed balls in $X$ are compact, so by the Arzel\`a--Ascoli theorem we may
pass to a subsequence for which $(g_j)$ and $(g_j^{-1})$ converge uniformly on
compact sets. The two limits preserve distances and are inverse to each other,
so the limit of $(g_j)$ is an isometry, and it sends $x$ to $y$. So $\Isom(X)$
acts transitively on $X$. By \cref{lem:isotropy} the group $K_p$ is transitive
on $U_pX$, and by conjugation $K_z$ is transitive on $U_zX$ for every $z\in
X$. Now let $\rho(x,y)=\rho(x',y')>0$. Choose an isometry $g$ with $gx=x'$,
and then $k\in K_{x'}$ whose derivative maps the initial velocity of a
unit-speed minimizing geodesic from $x'$ to $gy$ to that of one from $x'$ to
$y'$. As the two geodesics have the same length, $kgy=y'$. Hence $X$ is
two-point homogeneous.

Assume~\ref{it:tp-homogeneous}, let $p\in X$, and let $\ell>0$ be smaller than
the injectivity radius at $p$. For $\xi,\xi'\in U_pX$ the points
$\exp_p(\ell\xi)$ and $\exp_p(\ell\xi')$ have the same distance $\ell$ from $p$,
so some $k\in K_p$ maps the first to the second. Since the minimizing geodesics
from $p$ to these points are unique, $d_pk\,\xi=\xi'$. So $K_p$ is transitive on
$U_pX$ for every $p\in X$, and \cref{lem:isotropy} provides sets $S_p$ and $S_q$
satisfying the hypotheses of \cref{thm:two-centres} for all distinct
$p,q\in X$. The equivalent conditions of that theorem hold if and only if some
point other than $q$ lies at distance $\rho(p,q)$ from $p$. This is the case for
$q=\exp_p(\ell\xi)$ with $\xi\in U_pX$, which proves~\ref{it:tp-sets}.
\end{proof}

\section{The classical geometries}\label{sec:geometries}

We apply the preceding results to spheres, Euclidean spaces and
hyperbolic spaces. In dimension at least three everything needed is in
\cref{thm:two-centres,thm:compact-criterion}. For $\Sph^2$ we use
\cref{cor:compact,thm:compact-criterion}. The hyperbolic plane is
reached through the theorem of Boutonnet, Ioana and Salehi Golsefidy on
dense subgroups of simple Lie groups, whose consequence for Borel charges
we record first.

\subsection{Dense subgroups of Lie groups}\label{sec:dense}

The group $\R^d\rtimes\SO(d)$ consists of the maps $x\mapsto Ax+b$ with
$A\in\SO(d)$ and $b\in\R^d$, and $A$ is the \emph{rotation part} of this
map.

\begin{corollary}[label=cor:dense, name={Dense subgroups}]
Let $G$ be a connected Lie group, let $K\le G$ be a compact subgroup, let
$\Gamma\le G$ be a countable dense subgroup, and let $m$ be a nonzero
$G$-invariant Radon measure on $G/K$. Suppose that one of the following
holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G=\R^d\rtimes\SO(d)$ with $d\ge3$, and the rotation parts of some
finite nonempty symmetric subset of $\Gamma$ have a spectral gap for the
action on $\SO(d)$ by left translations.
\item $G$ is a simple Lie group, that is, its Lie algebra is simple, and in
some basis of the Lie algebra all matrices $\operatorname{Ad}(\gamma)$, $\gamma\in\Gamma$, have algebraic entries.
\end{enumerate}
Then there is a finite nonempty symmetric set $S\subseteq\Gamma$ such
that every $S$-invariant locally finite Borel charge on $G/K$ is a scalar
multiple of $m$.
\end{corollary}

The set $S$ can moreover be chosen in any given neighbourhood of the identity
of $G$, and independently of $K$ and $m$.

\begin{proof}
We prove the corollary with the additional assertion. Let $m_G$ be a left
Haar measure on $G$, and give $G$ a compatible left-invariant
metric~\cite[Theorem~2.B.2]{CdlH}. By \cite[Theorem~A]{BI} in case~(a) and
by \cite[Theorem~A]{BISG} in case~(b), the action of $\Gamma$ on $G$ by left
translations has local spectral gap on some nonempty relatively compact
open set, with a finite nonempty symmetric set $F\subseteq\Gamma$. Put
$\Delta=\langle F\rangle$. Since $G$ is connected, $\Delta$ acts minimally
on $G$ by \cref{prop:minimal}(a). So $\Delta$ is dense in $G$, and by
\cref{thm:rigidity} its action on $G$ has local spectral gap on every
nonempty relatively compact open set.

We show that $F$ has the required property for every $K$ and $m$. Let
$\pi\colon G\to G/K$ be the quotient map. Since $K$ is compact, $\pi$ is
proper, $\pi_*m_G$ is a $G$-invariant Radon measure of full support, and
$G/K$ has a compatible $G$-invariant metric, obtained by averaging the
metric of $G$ over right translations by $K$ and passing to the quotient.
Let $B\subseteq G/K$ be nonempty, relatively compact and open. Then so is
$\pi^{-1}(B)\subseteq G$, and the inequality on $\pi^{-1}(B)$ for the
functions $u\circ\pi$ with $u\in L^2(\pi_*m_G)$ is the inequality on $B$
for $u$. So the action of $\Delta$ on $G/K$ has local spectral gap on $B$.
It is also minimal, and by \cref{thm:rigidity} every $\Delta$-invariant
locally finite Borel charge on $G/K$ is a multiple of $\pi_*m_G$. The
$\Delta$-invariant charges are the $F$-invariant ones. In particular $m$ is
a multiple of $\pi_*m_G$, and the factor is positive because $m\ne0$.

Now let $U$ be a symmetric open neighbourhood of the identity in $G$. The
group $\Delta'=\langle\Delta\cap U\rangle$ is open in $\Delta$, and hence
closed in $\Delta$. Its closure in $G$ is a subgroup which contains $U$,
because $\Delta$ is dense, so this closure is $G$ by connectedness. Hence
$\Delta'=\Delta$, and every element of $F$ is a product of elements of
$\Delta\cap U$. Let $S$ consist of the finitely many factors and their
inverses. Every $S$-invariant charge is $F$-invariant, so $S$ has the
required properties.
\end{proof}

For finitely additive measures on all measurable sets with compact closure
which are invariant under $\Gamma$, the corresponding statements are
\cite[Corollary~C]{BI}, for $G$ and for $\R^d$, and
\cite[Corollary~E]{BISG}, for trivial $K$.

\subsection{Spheres, Euclidean spaces and hyperbolic spaces}\label{sec:three}

In these spaces the relatively compact sets are the bounded sets. Part~(a)
of the next theorem gives uniqueness already for charges invariant under a
finite set of orientation-preserving isometries.

\begin{theorem}[label=thm:geometries, name={The classical geometries}, store=thm-geometries]
Let $X$ be the sphere $\Sph^n$ with $n\ge2$, the Euclidean space $\R^d$
with $d\ge3$ or the hyperbolic space $\HH^d$ with $d\ge2$, and let $m$ be
its Riemannian volume.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a finite nonempty symmetric set $S$ of
orientation-preserving isometries of $X$ such that every $S$-invariant locally finite Borel charge on $X$ is a
scalar multiple of $m$.
\item If $X=\Sph^n$, then a finite nonempty symmetric set $S$ of
isometries has the uniqueness property in~\textup{(a)} if and only if it has a
spectral gap on $L^2(\Sph^n)$.
\item If $X$ has dimension at least three, then the set $S=S_p\cup S_q$
has the uniqueness property in~\textup{(a)} whenever $p\ne q$ are points of $X$
which are not antipodal points of a sphere, and $S_p$ and $S_q$ are
finite nonempty symmetric sets of isometries fixing $p$ and $q$ with
spectral gaps on $U_pX$ and $U_qX$. In dimension at least three such sets
$S_p$ and $S_q$ exist for all $p$ and $q$.
\end{enumerate}
If a finite nonempty symmetric set $S$ of isometries has the uniqueness
property in~\textup{(a)}, then every $S$-invariant finitely
additive function on the bounded Borel subsets of $X$ with values in
$[0,\infty]$ which is finite on some set with nonempty interior is also a
scalar multiple of $m$.
\end{theorem}

\begin{proof}
(b) This is \cref{cor:compact} for the normalized volume, because the nonzero
locally finite Borel charges on $\Sph^n$ are the positive multiples of the
probability charges on $\Bor(\Sph^n)$.

(c) If $X$ is $\R^d$ or $\HH^d$, then $X$ is noncompact. If $X=\Sph^n$ and
$q\ne-p$, then the points at distance $\rho(p,q)<\pi$ from $p$ form a
sphere of positive dimension. So condition~(1) of \cref{thm:two-centres}
holds in all cases, and the theorem gives the first assertion. The
isometries of $X$ fixing $p$ and preserving the orientation induce the
full rotation group of $U_pX$, and by \cref{thm:compact-criterion}, or by
the theorems of Margulis~\cite{Margulis}, Sullivan~\cite{Sullivan} and
Drinfeld~\cite{Drinfeld}, some finite symmetric set of rotations of $\Sph^{d-1}$, $d\ge3$, has a spectral gap.

(a) In dimension at least three this follows from~(c), with sets $S_p$ and
$S_q$ of orientation-preserving isometries. For $\Sph^2$ it follows
from~(b), since some finite symmetric subset of $\SO(3)$ has a spectral
gap on $\Sph^2$ by \cref{thm:compact-criterion}. The hyperbolic plane is $\mathrm{SL}_2(\R)/\SO(2)$, and the group
$\Gamma=\mathrm{SL}_2(\Q)$ is dense in $\mathrm{SL}_2(\R)$, because its
closure contains all elementary matrices. The matrices
$\operatorname{Ad}(\gamma)$, $\gamma\in\Gamma$, are rational in the
standard basis of the Lie algebra, which is simple. So \cref{cor:dense}(b)
applies.

It remains to prove the last assertion. Let $S$ have the uniqueness property
in~(a). By
\cref{prop:minimal}(b) the group $\langle S\rangle$ acts minimally on
$X$. If $\mu$ is an $S$-invariant function as in the statement which is
finite on a set with interior $V\ne\varnothing$, then the closure of a
bounded set is covered by finitely many translates of $V$ under
$\langle S\rangle$. Hence $\mu$ has finite values, and it is a locally
finite Borel charge.
\end{proof}


\begin{thebibliography}{99}
\raggedright

\bibitem{Banach} S. Banach, \emph{Sur le probl\`eme de la mesure},
Fund. Math. \textbf{4} (1923), 7--33.
\href{https://doi.org/10.4064/fm-4-1-7-33}{doi:10.4064/fm-4-1-7-33}.

\bibitem{BdS} Y. Benoist and N. de Saxc\'e, \emph{A spectral gap theorem in
simple Lie groups}, Invent. Math. \textbf{205} (2016), 337--361.
\href{https://doi.org/10.1007/s00222-015-0636-2}{doi:10.1007/s00222-015-0636-2}.
\href{https://arxiv.org/abs/1405.1808}{arXiv:1405.1808}.

\bibitem{BlockWeinberger} J. Block and S. Weinberger, \emph{Aperiodic
tilings, positive scalar curvature, and amenability of spaces}, J. Amer.
Math. Soc. \textbf{5} (1992), 907--918.
\href{https://doi.org/10.1090/S0894-0347-1992-1145337-X}{doi:10.1090/S0894-0347-1992-1145337-X}.

\bibitem{BG} J. Bourgain and A. Gamburd, \emph{A spectral gap theorem in
$\mathrm{SU}(d)$}, J. Eur. Math. Soc. \textbf{14} (2012), 1455--1511.
\href{https://doi.org/10.4171/JEMS/337}{doi:10.4171/JEMS/337}.
\href{https://arxiv.org/abs/1108.6264}{arXiv:1108.6264}.

\bibitem{BI} R. Boutonnet and A. Ioana, \emph{Local spectral gap in the
group of Euclidean isometries}, Int. Math. Res. Not. IMRN \textbf{2020},
no.~2, 466--486.
\href{https://doi.org/10.1093/imrn/rny029}{doi:10.1093/imrn/rny029}.
\href{https://arxiv.org/abs/1702.06323}{arXiv:1702.06323}.

\bibitem{BISG} R. Boutonnet, A. Ioana, and A. Salehi Golsefidy,
\emph{Local spectral gap in simple Lie groups and applications}, Invent.
Math. \textbf{208} (2017), 715--802.
\href{https://doi.org/10.1007/s00222-016-0699-8}{doi:10.1007/s00222-016-0699-8}.
\href{https://arxiv.org/abs/1503.06473}{arXiv:1503.06473}.

\bibitem{CdlH} Y. Cornulier and P. de la Harpe, \emph{Metric geometry of
locally compact groups}, EMS Tracts in Mathematics \textbf{25}, European
Mathematical Society, Z\"urich, 2016.
\href{https://doi.org/10.4171/166}{doi:10.4171/166}.

\bibitem{CJMST} C. T. Conley, S. Jackson, A. S. Marks, B. Seward, and
R. D. Tucker-Drob, \emph{Hyperfiniteness and Borel combinatorics}, J. Eur.
Math. Soc. \textbf{22} (2020), 877--892.
\href{https://doi.org/10.4171/JEMS/935}{doi:10.4171/JEMS/935}.
\href{https://arxiv.org/abs/1611.02204}{arXiv:1611.02204}. We use the
numbering of the arXiv version.

\bibitem{Drinfeld} V. G. Drinfeld, \emph{Finitely-additive measures on
$S^2$ and $S^3$, invariant with respect to rotations}, Funktsional. Anal.
i Prilozhen. \textbf{18} (1984), no.~3, 77. English transl.\ in Funct.
Anal. Appl. \textbf{18} (1984), 245--246.
\href{https://doi.org/10.1007/BF01086166}{doi:10.1007/BF01086166}.

\bibitem{FurmanShalom} A. Furman and Y. Shalom, \emph{Sharp ergodic
theorems for group actions and strong ergodicity}, Ergodic Theory Dynam.
Systems \textbf{19} (1999), no.~4, 1037--1061.
\href{https://doi.org/10.1017/S0143385799133881}{doi:10.1017/S0143385799133881}.

\bibitem{GMP} {\L}. Grabowski, A. M\'ath\'e, and O. Pikhurko,
\emph{Measurable equidecompositions for group actions with an expansion
property}, J. Eur. Math. Soc. \textbf{24} (2022), 4277--4326.
\href{https://doi.org/10.4171/JEMS/1189}{doi:10.4171/JEMS/1189}.
\href{https://arxiv.org/abs/1601.02958}{arXiv:1601.02958}.

\bibitem{Gorodski} C. Gorodski, \emph{An introduction to Riemannian
geometry}, lecture notes, preliminary version~2, Universidade de S\~ao
Paulo, 2016.
\href{https://users.ime.usp.br/~gorodski/teaching/mat5771-2021/riem-geom-gorodski-2016.pdf}{Available online}.

\bibitem{Helgason} S. Helgason, \emph{Differential geometry, {L}ie groups, and symmetric spaces},
Pure and Applied Mathematics \textbf{80}, Academic Press, New York, 1978. Corrected reprint, Graduate
Studies in Mathematics \textbf{34}, American Mathematical Society, Providence, RI, 2001.
\href{https://doi.org/10.1090/gsm/034}{doi:10.1090/gsm/034}.

\bibitem{Kechris1995} A. S. Kechris, \emph{Classical descriptive set
theory}, Graduate Texts in Mathematics \textbf{156}, Springer, New York,
1995.
\href{https://doi.org/10.1007/978-1-4612-4190-4}{doi:10.1007/978-1-4612-4190-4}.

\bibitem{Knapp} A. W. Knapp, \emph{Lie groups beyond an introduction},
second edition, Progress in Mathematics \textbf{140}, Birkh\"auser,
Boston, 2002.

\bibitem{LiEquid} W. Li, \emph{Borel equidecomposition and the absorption
of null sets}, preprint, 2026.
\href{https://hexagonmath.org/2612.09233v1}{Hexagon:2612.09233v1}.

\bibitem{Margulis} G. A. Margulis, \emph{Some remarks on invariant means},
Monatsh. Math. \textbf{90} (1980), 233--235.
\href{https://doi.org/10.1007/BF01295368}{doi:10.1007/BF01295368}.

\bibitem{MargulisEucl} G. A. Margulis, \emph{Finitely-additive invariant
measures on Euclidean spaces}, Ergodic Theory Dynam. Systems \textbf{2}
(1982), 383--396.
\href{https://doi.org/10.1017/S014338570000167X}{doi:10.1017/S014338570000167X}.

\bibitem{MT} J. Mycielski and G. Tomkowicz, \emph{Some theorems related to
a problem of Ruziewicz}, Bull. Pol. Acad. Sci. Math. \textbf{72} (2024),
no.~1, 1--5.
\href{https://doi.org/10.4064/ba231023-25-12}{doi:10.4064/ba231023-25-12}.

\bibitem{MyersSteenrod} S. B. Myers and N. E. Steenrod, \emph{The group
of isometries of a {R}iemannian manifold}, Ann. of Math. (2) \textbf{40}
(1939), 400--416.
\href{https://doi.org/10.2307/1968928}{doi:10.2307/1968928}.

\bibitem{Namioka} I. Namioka, \emph{F{\o}lner's conditions for amenable
semi-groups}, Math. Scand. \textbf{15} (1964), 18--28.
\href{https://doi.org/10.7146/math.scand.a-10723}{doi:10.7146/math.scand.a-10723}.

\bibitem{Orzechowski} K. Orzechowski, \emph{Measurable
equidecomposability and the Banach--Ruziewicz problem over locally
compact non-Archimedean valued fields}, preprint, 2026.
\href{https://arxiv.org/abs/2611.34308}{arXiv:2611.34308}.

\bibitem{Rosenblatt1981} J. Rosenblatt, \emph{Uniqueness of invariant
means for measure-preserving transformations}, Trans. Amer. Math. Soc.
\textbf{265} (1981), no.~2, 623--636.
\href{https://doi.org/10.1090/S0002-9947-1981-0610970-7}{doi:10.1090/S0002-9947-1981-0610970-7}.

\bibitem{Schmidt1981} K. Schmidt, \emph{Amenability, Kazhdan's
property $T$, strong ergodicity and invariant means for ergodic
group-actions}, Ergodic Theory Dynam. Systems \textbf{1} (1981), no.~2,
223--236.
\href{https://doi.org/10.1017/S014338570000924X}{doi:10.1017/S014338570000924X}.

\bibitem{Sullivan} D. Sullivan, \emph{For $n>3$ there is only one finitely
additive rotationally invariant measure on the $n$-sphere defined on all
Lebesgue measurable subsets}, Bull. Amer. Math. Soc. (N.S.) \textbf{4}
(1981), 121--123.
\href{https://doi.org/10.1090/S0273-0979-1981-14880-1}{doi:10.1090/S0273-0979-1981-14880-1}.

\bibitem{Tits} J. Tits, \emph{Sur certaines classes d'espaces homog\`enes
de groupes de {L}ie}, Acad. Roy. Belg. Cl. Sci. M\'em. Coll. in $8^\circ$
(2) \textbf{29} (1955), no.~3, 268~pp.

\bibitem{Wagon} G. Tomkowicz and S. Wagon, \emph{The Banach--Tarski
paradox}, second edition, Encyclopedia of Mathematics and its
Applications \textbf{163}, Cambridge University Press, Cambridge, 2016.
\href{https://doi.org/10.1017/CBO9781107337145}{doi:10.1017/CBO9781107337145}.

\bibitem{Wang} H.-C. Wang, \emph{Two-point homogeneous spaces}, Ann. of
Math. (2) \textbf{55} (1952), 177--191.
\href{https://doi.org/10.2307/1969427}{doi:10.2307/1969427}.

\end{thebibliography}
\end{document}